\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb}
\allowdisplaybreaks[2]
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{22,52,102}
\definecolor{citegreen}{RGB}{13,90,75}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=citegreen,urlcolor=linkblue,bookmarksnumbered=true,pdfauthor={Qiyue Tang},pdftitle={The weak Durfee inequality for isolated complete intersections}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}

\title[The weak Durfee inequality]{The weak Durfee inequality for isolated complete intersections}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{}
\begin{document}
\begin{abstract}
We prove that the Milnor number of a singular complex isolated complete intersection of dimension $n\ge3$ is strictly greater than $2^n$ times its geometric genus. We also bound the geometric genus in terms of the last polar multiplicity with the codimension-dependent coefficient of Kerner and N\'emethi.
\end{abstract}
\maketitle
\enlargethispage{5pt}\tableofcontents
\section{Introduction}
Let $(X,0)$ be a singular complex isolated complete intersection of dimension $n\ge3$. Let $r=\operatorname{edim}(X,0)-n$ and $N=n+r$. Denote by $\mu(X)$ the rank of the middle reduced homology of a Milnor fibre and by $p_g(X)$ the dimension of $(R^{n-1}\pi_*\mathcal O_Y)_0$ for a resolution $\pi:Y\to X$ which is an isomorphism off the origin.

\begin{theorem}\label{thm:weak}
We have $\mu(X)>2^n p_g(X)$. If $n=3$ and $r\ge4$, then
\[
 \mu(X)-8p_g(X)\ge 1+\frac{r^2-r-5}{32}\operatorname{mult}_0 X.
\]
\end{theorem}

For integers $m\ge r$ write $\left\{\begin{smallmatrix}m\\r\end{smallmatrix}\right\}$ for the number of partitions of an $m$-element set into $r$ nonempty subsets. Put
\[
 C_{n,r}=\binom{n+r-1}{n}\frac{(n+r)!}
 {r!\left\{\begin{smallmatrix}n+r\\r\end{smallmatrix}\right\}}.
\]
\begin{theorem}\label{thm:polar}
For a general hyperplane $H$ through $0$,
\[
 C_{n,r}p_g(X)\le \mu(X)+\mu(X\cap H).
\]
\end{theorem}

\subsection{Background}
For an isolated hypersurface singularity, Milnor identified the homotopy type of the Milnor fibre as a bouquet of middle-dimensional spheres \cite{Mil}. Hamm extended this description to isolated complete intersections \cite{Ham}. The number of spheres is $\mu$. On the resolution side, duality expresses $p_g$ as the colength of the module of top forms extending across the exceptional locus. This description allows one to compare the two invariants through lengths in a single local ring.

Durfee's conjectures arose from the intersection form of the Milnor fibre of a surface singularity \cite{D}. For a complete intersection surface, let $\mu_+,\mu_0,\mu_-$ denote its positive index, nullity and negative index. The identities
\[
 2p_g=\mu_++\mu_0,\qquad
 \mu=\mu_++\mu_0+\mu_-
\]
give $4p_g-\mu=\mu_+-\mu_-+\mu_0$. Thus nonpositivity of the signature gives $4p_g\le\mu+\mu_0$. The inequality $4p_g\le\mu$ controls the nullity as well. Durfee's stronger proposal for complete intersection surfaces was $6p_g\le\mu$ \cite[Conjecture 5.3]{D}.

For a weighted homogeneous hypersurface the weights determine a simplex and the geometric genus counts positive integral points in it. Yau and Zhang \cite{YZ} used estimates for this count to prove $(n+1)!p_g<\mu$ for singular weighted homogeneous hypersurfaces of dimension $n\ge2$. In the surface case Liu \cite{Li} gives a proof of the hypersurface inequality for arbitrary isolated singularities. For $n\ge3$, Du \cite{Du} proposes a proof for hypersurfaces by comparing Frobenius coefficients with a polar intersection. The length of this intersection is larger than the Milnor number by the Milnor number of a general section. The same difference occurs in Theorem~\ref{thm:polar}.

Kerner and N\'emethi \cite{KN0,KN1} exhibited homogeneous complete intersections for which the factorial bound fails. The dependence on codimension can already be seen when all equations have degree $d$. In this case the leading terms in their formulas, with $n,r$ fixed, are
\[
 \mu=\binom{n+r-1}{n}d^N+O(d^{N-1}),\qquad
 p_g=\frac{d^N}{N!}\sum_{i=0}^r(-1)^{r-i}\binom ri i^N+O(d^{N-1}).
\]
The sum counts surjections onto an $r$-element set. Consequently $\mu/p_g$ tends to $C_{n,r}$. Kerner and N\'emethi proved the bound $C_{n,r}p_g\le\mu$ for homogeneous complete intersections of dimension at least three \cite{KN1} and a strict bound for Newton nondegenerate complete intersections with sufficiently large convenient diagrams \cite{KN2}. For surfaces in arbitrary codimension and for positive-weight quasihomogeneous complete intersections of codimension two, see \cite{Ta}.

The constant in Theorem~\ref{thm:weak} is optimal among constants independent of $r$. Indeed, for independent uniform variables $U_i$ on $[0,1]$ and $S_r=\sum_{i=1}^r U_i$ we will see that
\[
 C_{n,r}=\frac{n!\binom{n+r-1}{n}}{\mathbb E S_r^n}.
\]
Since $S_r/r$ has mean $1/2$ and variance $1/(12r)$, its $n$th moment tends to $2^{-n}$ by the Lipschitz bound for $t^n$ on $[0,1]$. The numerator divided by $r^n$ tends to one. Taking first $d$ and then $r$ to infinity proves the assertion.

\subsection{Proof of the theorems}
The proof of Theorem~\ref{thm:polar} uses the Frobenius coefficient method of \cite{Du}. With several equations, the filtration by powers of the defining ideal produces a truncated polynomial algebra in $r$ normal variables. Its degree pieces receive products of Jacobian columns. We estimate their colengths by passing to ordinary ideals of initial coefficients. At a fixed total degree the truncation cuts a simplex by coordinate inequalities. Averaging over this region gives the moment $\mathbb E S_r^n$, while the full simplex gives the Buchsbaum--Rim multiplicity.

Comparison with successive linear sections then proves Theorem~\ref{thm:weak} except in dimension three and codimension at least four. In dimension three we vary the allowed order along the exceptional divisor of the blowup. The estimate for sections of twisted symmetric powers has a cubic error. To lift the sections to differential operators we use the logarithmic characteristic cycle theorem \cite{Wu} and the Koszul complex of the central $p$th powers. The resulting quadratic and cubic errors are estimated at the shift $(r+1)/2$. A trace calculation for the general surface section supplies the remaining term.

\section{Residues and truncated symmetric powers}\label{sec:cart}

Let $(X,0)$ be a complex isolated complete intersection of dimension
$n\geq 2$ in minimal embedding dimension $N=n+r$. We choose a polynomial
representative $f_1,\ldots,f_r$ by finite contact determinacy \cite{G}. Indeed,
the cokernel of the Jacobian matrix over $\mathcal O_{X,0}$ has finite
length by the Jacobian criterion, which is the finite codimension
criterion for contact determinacy. In fact, if $P$ is the ambient analytic
local ring and $g=(g_1,\ldots,g_r)^{\mathsf t}$ the column of analytic
equations, the extended tangent space
$(g_1,\ldots,g_r)P^r+\sum_i P\,\partial g/\partial x_i$
has finite colength. Requiring coordinate changes to fix the origin
replaces $P$ in the sum by its maximal ideal, increasing the colength
by at most $N$. The analytic contact determinacy theorem therefore
permits truncation at sufficiently high order. Contact equivalence acts on the full Jacobian matrix over the quotient by an isomorphism of local rings and invertible row and column operations. Indeed the terms obtained by differentiating the change of generators vanish modulo the equations, and the chain rule gives the change of columns. Its Buchsbaum--Rim multiplicity is therefore preserved. By \cite[Proposition 7.4.11]{G} this multiplicity equals $\mu(X)+\mu(X_H)$ for a general hyperplane $H$, where $X_H=X\cap H$. The algebraic and analytic local rings have the same completion, and completion preserves finite lengths. Since the Milnor number is invariant under analytic isomorphism, the Milnor number of the general section is preserved as well. We take the flag after this replacement. Write $S$ for the local ring of the ambient affine
space at $0$, $I=(f_1,\ldots,f_r)$, $A=S/I$, and $\mathfrak m$ for
the ideal of the origin in either ring. Put
\[
 \eta=dx_1\wedge\cdots\wedge dx_N,\qquad
 \omega=\operatorname{Res}_X\frac{\eta}{f_1\cdots f_r}.
\]
Adjunction identifies $\omega_X$ with $A\omega$. We use the same
notation for a germ and a sufficiently small representative.

\subsection{The canonical filtration}
Choose a projective log resolution $\pi:Y\to X$ of $\mathfrak m$,
isomorphic away from $0$. Write
$\mathfrak m\mathcal O_Y=\mathcal O_Y(-B)$, $B=\sum_E b_E E$.
For $t\in\mathbb R$ put
\[
 J(t)=\{a\in A:\operatorname{ord}_E(\pi^*(a\omega))\geq
                  \lfloor tb_E\rfloor\text{ for every }E\},
 \qquad H_X(t)=\ell_A(A/J(t)).
\]
Orders of forms are computed in a regular local generator of $\omega_Y$.
Since $X$ is Cohen--Macaulay and smooth in codimension one, it is
normal. Thus a coefficient regular off $0$ extends to $X$, giving
$J(t)\omega=\pi_*\omega_Y(-\lfloor tB\rfloor)$ even for negative $t$.
The quotient is supported at $0$. In particular
\begin{equation}\label{cart:pg}
 H_X(0)=p_g(X).
\end{equation}
By Grauert--Riemenschneider vanishing and duality we have
$R\pi_*\mathcal O_Y\simeq{}$
$R\mathcal{H}om_X(\pi_*\omega_Y,\omega_X)$. The long exact Ext sequence of
$0\to\pi_*\omega_Y\to\omega_X\to\omega_X/\pi_*\omega_Y\to0$
and the local freeness of $\omega_X$ identify $R^{n-1}\pi_*\mathcal O_Y$ with the $n$-th Ext of the
finite length quotient $\omega_X/\pi_*\omega_Y$ into $\omega_X$. Local duality preserves its
length. The length on the left is the geometric genus.

Take $z=x_N$ general, so that $\operatorname{ord}_E(z)=b_E$ for all
$E$. Indeed the coefficients giving higher order on any fixed $E$
form a proper linear subspace. We choose coordinates with this form
as the last coordinate. Hence $(J(t):z)=J(t-1)$. The sequence
\[
 0\longrightarrow A/J(t-1)\xrightarrow{\,z\,} A/J(t)
 \longrightarrow A/(J(t),z)\longrightarrow0
\]
shows that $H_X(t)-H_X(t-1)$ is nondecreasing. Since $H_X$ is
nondecreasing as well, summing the consecutive differences from
$0$ to $\lfloor t\rfloor$ in either direction gives
\begin{equation}\label{cart:convex}
 H_X(t)\geq H_X(0)+\lfloor t\rfloor\big(H_X(1)-H_X(0)\big).
\end{equation}
For $n\geq3$ put $X_H=X\cap(z=0)$. For integers $k\geq0$ one has
\begin{equation}\label{cart:section}
 H_X(k+1)-H_X(k)=H_{X_H}(k).
\end{equation}
Here the filtration on $X_H$ uses the strict transform $Y_H$,
smooth and transverse to the exceptional strata by Bertini applied
to the pullbacks of linear forms divided by the equation of $B$.
The divisor of $z$ is $B+Y_H$. Tensoring the residue sequence along
$Y_H$ by $\mathcal O_Y(-kB)$ and using multiplication by $z$ to
identify the middle term gives
\[
 0\to\omega_Y(-kB)\xrightarrow{\,z\,}\omega_Y(-(k+1)B)
 \to\omega_{Y_H}(-kB|_{Y_H})\to0 .
\]
The first term has vanishing higher direct images by relative
Kawamata--Viehweg vanishing, since $-B$ is relatively generated
and $\pi$ is birational. On the smooth open set the last map takes
the residue of a form divided by $z$. Thus, in the generator
$\operatorname{Res}_{X_H}(\omega/z)$, its image after pushforward
is exactly the reduction of $J(k+1)$ modulo $z$. This proves
\eqref{cart:section} by the preceding length sequence.

\subsection{Reduction and coefficient extraction}
Spread the affine representative, the projective modification,
the divisors and the chosen forms over a finitely generated integral
$\mathbb Z$-subalgebra of $\mathbb C$. We work over a dense open of
its spectrum. We may retain the regular sequence, smoothness off the
section $0$, smoothness of $Y$ over the base, relative normal crossings
and the identities of divisors above. On any fixed bounded interval
there are only finitely many divisors $\lfloor tB\rfloor$. For these
sheaves, generic base change for proper pushforwards and generic
flatness of the cokernels preserve the pushforward inclusions in
$\omega_X$ and their quotients. More explicitly, each quotient is
killed by a fixed power of $\mathfrak m$ after localization of the
base, hence is finite over the base and becomes free after further
localization. Its rank gives the same length on each fiber. This
argument also preserves any fixed finite list of inclusions of powers
of $\mathfrak m$ and lengths of quotients supported at the origin.

Use the same letters for objects on a good closed fiber with perfect
residue field $k$ of characteristic $p$. Write $q=p-1$ and
$\mathbf q_m=(q,\ldots,q)$ of length $m$. Bars denote reduction modulo
$I$. Frobenius gives a unique expression
\[
 G=\sum_{0\leq\rho\leq\mathbf q_N} x^\rho c_\rho^p,\quad c_\rho\in S.
\]
The inequalities on vectors are componentwise. The assertion follows
from the monomial basis over the subring of $p$-th powers, also after
localization since $1/b=b^{p-1}/b^p$ for a unit $b$.

\begin{lemma}\label{cart:coeff}
Let $\Delta$ be an $r$-rowed minor of the Jacobian matrix. For
$G=(f_1\cdots f_r)^q\Delta$, the coefficients above satisfy
\[
 \operatorname{ord}_E(\bar c_\rho\omega)\geq
 \left\lfloor\frac{(Nq-|\rho|+n)b_E-1}{p}\right\rfloor .
\]
In particular $\bar c_\rho\in J(0)$.
\end{lemma}
\begin{proof}
The Cartier operator on top forms \cite{MS} extracts the coefficient of
$x^{\mathbf q_N}$ in the Frobenius basis and takes its $p$-th root.
In particular it sends $x^{\mathbf q_N-\rho}G\eta$ to $c_\rho\eta$.
On $X_{\rm reg}$ this gives
\[
 \bar c_\rho\omega=C_X(x^{\mathbf q_N-\rho}\bar\Delta\omega).
\]
To see this, take \'etale coordinates $(f_1,\ldots,f_r,u_1,\ldots,u_n)$
at a smooth point and absorb the unit of the volume form into its
coefficient. In the expansion of that coefficient times
$x^{\mathbf q_N-\rho}\Delta$, multiplication by $\prod_a f_a^q$
makes precisely the terms of residue exponent zero in every $f_a$
eligible for Cartier extraction. Reduction of the extracted coefficient
modulo $I$ then gives the extraction in the $u$ variables on $X$.
The volume unit restricted to $X$ is the factor expressing $\omega$
in the $u$ coordinates.

Cartier on rational forms agrees on the common smooth open of $X$
and $Y$. The form $\bar\Delta\omega$ equals, up to sign, the wedge of
the $n$ coordinate differentials complementary to the minor. Locally
at the generic point of $E$, write $x_i=t^{b_E}u_i$ with $t$ a
uniformizer and $u_i$ regular. Each differential contributes a factor
$t^{b_E}$ and at most one copy of $dt/t$ occurs in a nonzero wedge.
The input therefore has order at least $(Nq-|\rho|+n)b_E-1$.
If a top form has order at least $a$, extracting the factor
$t^{p\lfloor a/p\rfloor}$ and using regularity of Cartier on regular
forms proves the stated bound.
\end{proof}

\subsection{Normal symbols}
Write $Q=(\partial f_a/\partial x_i)_{a\leq r,\,i<N}$,
$M=\operatorname{im}(Q:A^{N-1}\to A^r)$ and $D=I_r(Q)A$.
By the L\^e--Greuel formula, $D$ has finite colength for a general
hyperplane in characteristic zero. We retain $\mathfrak m^c\subset D$
for some fixed $c$ on the good fibers. The adjugate of each
square submatrix gives $D A^r\subset M$. Put
\[
 R=rq,\qquad T=A[y_1,\ldots,y_r]/(y_1^p,\ldots,y_r^p).
\]
In its degree $d$ part $T_d$ let $U_d$ be the $A$-span of the products
of $d$ linear forms from the columns of $Q$, with $U_0=A$.

\begin{proposition}\label{cart:prop}
For every good reduction one has
\begin{equation}\label{cart:untwisted}
 p^N p_g(X)\leq \sum_{d=0}^{R}\ell_A(T_d/D U_d),
\end{equation}
where $p_g(X)$ is computed on the original complex germ.
\end{proposition}
\begin{proof}
Let $\widetilde J$ be the inverse image of $J(0)$ in $S$. For an
ideal $L$ write $L^{[p]}=(a^p:a\in L)$. Lemma~\ref{cart:coeff} gives
$G\in\widetilde J^{[p]}$ for each minor of $Q$. For a multi-index
$\alpha$ let $\partial^{[\alpha]}G=[w^\alpha]G(x+w)$. Whenever
$0\leq\alpha\leq\mathbf q_N$, this Hasse derivative preserves
$\widetilde J^{[p]}$ since a $p$-th power contributes only its constant
coefficient in the relevant box of exponents. Let $W$ be generated by
$I^{[p]}$ and all such derivatives for all minors, with $\alpha_N=0$
and $|\alpha|\leq R$. By the Frobenius basis and \eqref{cart:pg},
\[
 p^N p_g(X)=\ell_S(S/\widetilde J^{[p]})\leq\ell_S(S/W).
\]

Filter $S/I^{[p]}$ by powers of $I$. The associated graded ring is
$A[\xi_1,\ldots,\xi_r]/(\xi_1^p,\ldots,\xi_r^p)$ with $\xi_a$ the
class of $f_a$. Indeed after completion one can extend $f_1,\ldots,f_r$
to a system of parameters. The complete regular ring is finite free
over the power series ring in these parameters by Cohen--Macaulayness.
Over that subring the description follows from the monomial basis,
and free base change followed by faithful flat descent proves it in $S$.

For $|\alpha|=d$ the derivative lies in $I^{R-d}$.
To attain this degree, exactly $d$ distinct copies of the equations
must each contribute a linear term and $\Delta$ must contribute its
constant term. Since $\binom{q}{a}=(-1)^a$ in $k$, the symbol is
\[
 (-1)^d\bar\Delta
 \sum_{\substack{0\leq\gamma\leq\mathbf q_r\\|\gamma|=d}}
 \xi^{\mathbf q_r-\gamma}
 [w^\alpha]\prod_{a=1}^r\left(\sum_{i<N} Q_{ai}w_i\right)^{\gamma_a}.
\]
Identify this degree $R-d$ component with $T_d$ by the $A$-linear
isomorphism $\xi^{\mathbf q_r-\gamma}\mapsto y^\gamma/\gamma!$,
where $\gamma!=\prod_a\gamma_a!$. The symbol becomes
\begin{equation}\label{cart:symbol}
 \frac{(-1)^d\bar\Delta}{\alpha!}
 \prod_{i<N}\left(\sum_a Q_{ai}y_a\right)^{\alpha_i}.
\end{equation}
Indeed for a matrix of exponents $(m_{ai})$ with row sums $\gamma$
and column sums $\alpha$, the two multinomial factors before dividing
by the respective factorials are $\gamma!/\prod m_{ai}!$ and
$\alpha!/\prod m_{ai}!$. All these factorials are units, even when
$d\geq p$. A product containing $p$ copies of one column vanishes in
$T$. Consequently the initial submodule of $W/I^{[p]}$ in this layer
contains $D U_d$. The quotients have finite length since
$\mathfrak m^{c(d+1)}T_d\subset D U_d$. Adding the length bounds over
the finite filtration proves \eqref{cart:untwisted}.
\end{proof}

\subsection{Varying the order of vanishing}
For $j\in\mathbb Z$ set
\[
 t_{j,\beta}=\frac{Nq-|\beta|-j+n-1}{p},\qquad
 K_j=\left\{\sum_{0\leq\beta\leq\mathbf q_N}x^\beta c_\beta^p:
                    \bar c_\beta\in J(t_{j,\beta})\right\}.
\]
We take $j/p$ in a fixed bounded interval and retain the finitely many
filtration ideals required by these thresholds. Multiplication by $x_i$
replaces $\beta$ by $\beta+e_i-p\epsilon e_i$, where $\epsilon$ equals
one for $\beta_i=q$ and zero otherwise. The new coefficient is
$x_i^\epsilon c_\beta$, and the threshold changes by
$\epsilon-1/p$. Since $\operatorname{ord}_E(x_i)\geq b_E$, membership
is preserved. Stability under multiplication by $p$-th powers and the
Frobenius basis now show that $K_j$ is an ideal. It contains $I^{[p]}$.
By the direct sum decomposition over the perfect residue field,
\[
 \ell_S(S/K_j)=\sum_{0\leq\beta\leq\mathbf q_N}H_X(t_{j,\beta}).
\]
If $j/p\to\delta$ and $S_N$ denotes the sum of $N$ independent
uniform random variables on $[0,1]$, then
\begin{equation}\label{cart:limit}
 \lim_{p\to\infty}p^{-N}\ell_S(S/K_j)
      =\mathbb E H_X(S_N-\delta).
\end{equation}
Indeed the step function has only finitely many jumps on the relevant
interval. Their inverse images under $u\mapsto N-\sum_i u_i-\delta$
are hyperplanes of measure zero. Integrating the associated bounded
grid functions and replacing $u_i$ by $1-u_i$ proves the formula.
In particular, for thresholds $(Nq-|\beta|-d)/p$ we use $j=d+n-1$,
so the limiting shift is still $\lim d/p$.

For any integers $v_d\geq\max(0,d-j)$ one has
\begin{equation}\label{cart:twisted}
 \ell_S(S/K_j)\leq
 \sum_{d=0}^R\ell_A(T_d/\mathfrak m^{v_d}D U_d).
\end{equation}
Indeed, in the expansion of $x^\lambda\partial^{[\alpha]}G$, with
$|\lambda|=v_d$, $|\alpha|=d$, $0\leq\alpha\leq\mathbf q_N$ and
$\alpha_N=0$, only indices $\rho\geq\alpha$
survive. Write $\rho-\alpha+\lambda=\beta+p\nu$ with
$0\leq\beta\leq\mathbf q_N$. Up to a scalar the coefficient at $\beta$
is $x^\nu c_\rho$ since translation of the residue indices is a
permutation. Lemma~\ref{cart:coeff} bounds the order of the resulting
form from below by
\[
 \left\lfloor\frac{(Nq-|\beta|-d+v_d+n)b_E-1}{p}\right\rfloor
 \geq \lfloor t_{j,\beta}b_E\rfloor .
\]
Thus the ideal generated by $I^{[p]}$ and the weighted derivatives
lies in $K_j$. In the filtration used for \eqref{cart:symbol} its
initial submodule contains $\mathfrak m^{v_d}D U_d$ in degree $R-d$,
which proves \eqref{cart:twisted}.

\section{Truncated symmetric powers and polar multiplicities}

In this section $S$ denotes a symmetric algebra. Let $(A,\mathfrak m)$
be the local ring at a closed point of a reduced
Cohen--Macaulay complex variety of pure dimension $n\ge1$. Write
$N=n+r$, $F=A^r$, $S=\operatorname{Sym}_A F=A[y_1,\ldots,y_r]$.
For a submodule $\mathfrak m^cF\subset M\subset\mathfrak mF$,
$c\ge1$, let $R_j$ be the degree $j$ part of the subalgebra of $S$
generated by $M$. We normalize the Buchsbaum--Rim multiplicity $L$ of
$M$ in $F$ by
\[
 \ell_A(S_j/R_j)=\frac{L}{(N-1)!}j^{N-1}+O(j^{N-2}).
\]
We use $\subset$ for inclusion allowing equality. For an integer $b>0$ set
$T_b=S/(y_1^b,\ldots,y_r^b)$ and let $U_{b,j}$ be the image of $R_j$
in $(T_b)_j$. Write $|x|=\sum_i x_i$ for $x\in\mathbb R_{\ge0}^r$.

\begin{proposition}\label{br:cube}
Let $w$ be a bounded nonnegative Riemann integrable function on $[0,r]$.
Let $D$ be an ideal containing $\mathfrak m^a$ for some fixed integer $a\ge0$.
Then
\[
 \limsup_{b\to\infty} b^{-N}\sum_{j=0}^{r(b-1)}w(j/b)
 \ell_A((T_b)_j/DU_{b,j})
 \le \frac{(r-1)!\,L}{(N-1)!}\int_{[0,1]^r}w(|x|)|x|^n\,dx.
\]
The same inequality holds with the left side computed on a sequence of
closed fibers of a spread of the data, with $b=p$ the residue
characteristic tending to infinity. One sequence works for every $w$
and any prescribed finite collection of such data and dense open
conditions on a common integral spread.
\end{proposition}

\begin{proof}
Fix a monomial order. For $|\alpha|=j$ let $I_\alpha$ be the ideal of
coefficients at $y^\alpha$ of elements of $R_j$ whose larger coefficients
vanish. Multiplication of forms gives
\[
 I_0=A,\qquad \mathfrak m^{c|\alpha|}\subset I_\alpha
 \subset\mathfrak m^{|\alpha|},\qquad
 I_\alpha I_\beta\subset I_{\alpha+\beta}.
\]
In fact each product of $j$ elements of $\mathfrak m^c$ times
$y^\alpha$ belongs to $R_j$. Filter $S_j$ by the spans of the first
monomials in increasing order. The factor at $\alpha$ in the induced
filtration of $S_j/R_j$ is $A/I_\alpha$. In the truncated ring each
form witnessing a coefficient at a surviving monomial still witnesses
that coefficient. Multiplying these forms by $D$ gives
\begin{align}
 \ell_A(S_j/R_j)&=\sum_{|\alpha|=j}\ell_A(A/I_\alpha),\label{br:full}\\
 \ell_A((T_b)_j/DU_{b,j})&\le
 \sum_{\substack{|\alpha|=j\\\alpha_i<b\ \forall i}}
 \ell_A(A/DI_\alpha).\label{br:trunc}
\end{align}

Choose a system of parameters $z_1,\ldots,z_n$. If $J\supset\mathfrak m^u$,
the map from $A/\mathfrak m^{i-1}J$ to $A/\mathfrak m^i J$
given by multiplication by $z_1$ has cokernel $A/(\mathfrak m^i J,z_1)$.
Consequently
\begin{equation}\label{br:error}
 \ell_A(A/\mathfrak m^v J)-\ell_A(A/J)
 \le\sum_{i=1}^v\ell_A(A/(\mathfrak m^{u+i},z_1))
 \le C v(u+v+1)^{n-1}.
\end{equation}
Indeed, modulo $z_1$ the $(u+i)$th power of the remaining parameter
ideal lies in $\mathfrak m^{u+i}$, and the length modulo this power
is $\ell_A(A/(z_1,\ldots,z_n))\binom{u+i+n-2}{n-1}$
by regularity of the sequence. Likewise
$\ell_A(A/\mathfrak m^u)\le C(u+1)^n$.
These bounds are uniform on Cohen--Macaulay fibers preserving the
parameter length. Taking $v=a$ shows that replacing $DI_\alpha$ by
$I_\alpha$ in the sum on the right of \eqref{br:trunc} costs
$O(b^{N-1})$ after summing over $j$.

For $\beta\in\mathbb N^r\setminus\{0\}$, the ideals $I_{k\beta}$ form
a graded family of primary ideals. Since $A$ is excellent and reduced,
it is analytically unramified. By Cutkosky's volume formula \cite[Theorem 6.5]{Cu}, with $e_A(J)$ denoting Hilbert--Samuel multiplicity,
\begin{equation}\label{br:ray}
 G(\beta):=\lim_{k\to\infty} k^{-n}\ell_A(A/I_{k\beta})
 =\lim_{k\to\infty}\frac{e_A(I_{k\beta})}{n!k^n}.
\end{equation}
Passing to subsequences gives a homogeneous extension of degree $n$
to rational points of the orthant, with $G(0)=0$. The
Teissier--Rees--Sharp inequality for ideals \cite{RS} gives
\[
 e_A(I_{k(\beta+\gamma)})^{1/n}
 \le e_A(I_{k\beta}I_{k\gamma})^{1/n}
 \le e_A(I_{k\beta})^{1/n}+e_A(I_{k\gamma})^{1/n}.
\]
Thus $G^{1/n}$ is subadditive and homogeneous of degree one.
Both $G^{1/n}$ and $G$ are convex. The bound $0\le G(x)\le C'|x|^n$
gives a continuous extension to the open orthant. Indeed, the secant
slopes parallel to each coordinate on a rational box are bounded by
the oscillation on a larger interior box divided by the distance
between their boundaries.

Suppose $\alpha_b/b\to x$ with all coordinates positive. Choose rational
$u=\beta/d$ strictly below $x$ coordinatewise. With $k=\lfloor b/d\rfloor$
we have $\alpha_b\ge k\beta$ eventually. The inclusion
$I_{\alpha_b}\supset I_{k\beta}\mathfrak m^{c|\alpha_b-k\beta|}$
and \eqref{br:error} imply
\begin{equation}\label{br:compare}
 \ell_A(A/I_{\alpha_b})\le\ell_A(A/I_{k\beta})
 +O\bigl(|\alpha_b-k\beta|(|\alpha_b|+1)^{n-1}\bigr).
\end{equation}
The constant is independent of $u$, since in \eqref{br:error} the
two exponents are $c|k\beta|$ and $c|\alpha_b-k\beta|$. For a rational vector
$\gamma/d'$ strictly above $x$, apply the same comparison from
$\alpha_b$ to $\lceil b/d'\rceil\gamma$. Dividing by $b^n$ and
letting both rational vectors approach $x$ gives the limit $G(x)$.

On the simplex $\Delta=\{t\ge0:|t|=1\}$ let $dt=dt_1\cdots dt_{r-1}$,
of total mass $1/(r-1)!$, with mass one for $r=1$.
Using \eqref{br:full} at $j=b$ gives
\begin{equation}\label{br:simplex}
 \int_\Delta G(t)\,dt=\frac{L}{(N-1)!}.
\end{equation}
Indeed, take $\alpha_i=\lfloor bt_i\rfloor$ for $i<r$ and
$\alpha_r=b-\sum_{i<r}\alpha_i$. For $r\ge2$ the cells meeting
$\sum_{i<r}t_i=1$ number $O(b^{r-2})$, each contributing
$O(b^{1-r})$ to the normalized sum. On the remaining cells the
normalized step functions converge almost everywhere and are uniformly
bounded. For $r=1$ use \eqref{br:ray} directly.

We next construct the sequence of reductions. For each fixed
$\beta\ne0$ choose a parameter reduction $Q_\beta$ of $I_\beta$,
using the infinite residue field. Then
$\ell_A(A/Q_\beta)=e_A(I_\beta)$ by Cohen--Macaulayness.
For every generator of $Q_\beta$ choose a witnessing form expressed
as a sum of products of generators of $M$ with coefficients in $A$.
Any finite collection of these identities spreads out over a finitely
generated integral $\mathbb Z$-algebra after adjoining finitely many
coefficients and localizing. Denominators in the local ring remain
units by keeping their values at the section nonzero.
For a fixed primary ideal containing $\mathfrak m^h$ we preserve its
quotient lengths modulo $\mathfrak m^h$ and $\mathfrak m^{h+1}$ by
preserving ranks of finite jet matrices. Their equality gives the
containment on the fibers by Nakayama's lemma. The same argument
preserves $\mathfrak m^c F\subset M$ and $\mathfrak m^a\subset D$.
The Koszul complex of the fixed parameters is exact in positive
degrees near the section after shrinking, and generic freeness of
its finitely many terms, boundaries and homology preserves this on
fibers. Together with preservation of the parameter length this gives
Cohen--Macaulay local rings of dimension $n$.

Enumerate the choices and at step $i$ preserve the first $i$ and all
prescribed open conditions. One can choose closed points with strictly
increasing residue characteristics since the image of each dense open
of the enlarged spread contains an open of $\operatorname{Spec}\mathbb Z$.
Lengths at the section are unchanged by residue field extension.
Thus, on all sufficiently late fibers for each fixed $\beta$,
\[
 I^{(p)}_{k\beta}\supset Q_{\beta,p}^k,\qquad
 \ell_{A_p}(A_p/Q_{\beta,p}^k)=
 e_A(I_\beta)\binom{k+n-1}{n}\quad(k\ge1).
\]
Here $I^{(p)}$ denotes the coefficient ideals formed on that fiber.
Indeed the chosen forms first give $Q_{\beta,p}\subset I^{(p)}_\beta$.
Multiplication gives the assertion for $k\beta$, and the associated
graded ring of a parameter ideal in the Cohen--Macaulay fiber is a
polynomial ring in $n$ variables over the parameter quotient.
For $\alpha_p/p\to x$ and $u=\beta/d<x$ as above, fix $m\ge1$,
take $k=\lfloor p/(md)\rfloor$, and apply \eqref{br:compare} on
the fiber starting at $km\beta$. We obtain
\[
 \limsup_p p^{-n}\ell_{A_p}(A_p/I^{(p)}_{\alpha_p})
 \le\frac{e_A(I_{m\beta})}{n!(md)^n}
 +O\bigl(|x-u|(|x|+1)^{n-1}\bigr).
\]
Let $m$ tend to infinity in \eqref{br:ray}, then let $u$ tend to $x$.
This gives the upper bound $G(x)$. Consequently in both settings
the left side of the proposition is at most
$\int_{[0,1]^r}w(|x|)G(x)\,dx$. Indeed, use \eqref{br:trunc} with
$\alpha_i=\lfloor bx_i\rfloor$ and apply reverse Fatou to the
uniformly bounded step functions. The inverse image under $x\mapsto|x|$
of the discontinuity set of $w$ has measure zero by Fubini's theorem.

It remains to compare angular averages. Replace $G$ by its permutation
average $H$ in the cube and simplex integrals. Take $t$ uniformly on
$\Delta$, and order its coordinates $t_1^\downarrow\ge\cdots\ge
t_r^\downarrow$. Put $t_{r+1}^\downarrow=0$ and
$u_i=i(t_i^\downarrow-t_{i+1}^\downarrow)$. This linear map sends
the ordered simplex bijectively onto $\Delta$, with inverse
$t_i^\downarrow=\sum_{k=i}^r u_k/k$. Thus $u$ is uniform on $\Delta$.
Its partial sums $V_i=\sum_{k\le i}u_k$, $i<r$, have the law of the
order statistics of $r-1$ independent uniform variables on $[0,1]$,
since both laws have constant density on the ordered region. For each
$h$ put $a_k=\min(h,k)/k$. Then
\[
 \sum_{i\le h}t_i^\downarrow
 =a_r+\sum_{k<r}(a_k-a_{k+1})V_k.
\]
All coefficients of $V_k$ are nonnegative. Increasing the original
independent variables thus increases the ordered vector in the
majorization order. The majorization theorem expresses the smaller
vector as a convex combination of permutations of the larger one.
By convexity and symmetry both $H(t)$ and $\max t_i$ are increasing
functions of the original variables. Two such functions have
nonnegative covariance, by conditioning successively on the variables
and using $2\operatorname{Cov}(f(X),g(X))=
\mathbb E[(f(X)-f(X'))(g(X)-g(X'))]$ for an independent copy $X'$.
Apply this to $H$ and $\mathbf 1_{\{\max t_i>1/s\}}$ to get
\[
 \mathbb E[H(t)\mathbf 1_{\{\max t_i\le1/s\}}]
 \le \mathbb E[H(t)]\mathbb P(\max t_i\le1/s).
\]
For $r=1$ equality holds. In coordinates $x=st$, $dx=s^{r-1}ds\,dt$,
and $x$ belongs to the cube precisely when $\max t_i\le1/s$ for $s>0$.
Homogeneity and \eqref{br:simplex} now give the proposition.
\end{proof}

For $w=1$, expansion of $\int_{[0,1]^r}\exp(t|x|)\,dx$ gives
\[
 \int_{[0,1]^r}|x|^n\,dx
 = n![t^{n+r}](e^t-1)^r
 =\frac{n!\,r!}{(n+r)!}\left\{\begin{matrix}n+r\\r\end{matrix}\right\}.
\]
Thus the bound in Proposition~\ref{br:cube} is $L/C_{n,r}$.

\subsection{General linear sections}

\begin{proposition}\label{br:flag}
For a reduced very general hyperplane section $A'=A/(z)$ of dimension
$n-1\ge1$, let $L'$ be the Buchsbaum--Rim multiplicity of the image
of $M$ in $(A')^r$. Put $e=e_A(\mathfrak m)$. Then
\[
 \left(\frac L{e\binom{N-1}n}\right)^{1/n}
 \ge\left(\frac{L'}{e\binom{N-2}{n-1}}\right)^{1/(n-1)}
 \ge 1.
\]
\end{proposition}
\begin{proof}
Take $z$ general for the mixed multiplicity formula for all the
countably many $I_\alpha$ above, which is possible over $\mathbb C$.
Here very general means outside a countable union of proper closed subsets.
 
The coefficient ideals $I'_\alpha$ on the section contain
$I_\alpha A'$ by restriction of witnessing forms. Write
$e_A(I^{[n-1]},\mathfrak m^{[1]})$ for the mixed multiplicity
with $n-1$ copies of $I$ and one copy of $\mathfrak m$.
For $\alpha\ne0$ the general-element formula and monotonicity give
\[
 e_{A'}(I'_\alpha)\le e_A(I_\alpha^{[n-1]},\mathfrak m^{[1]})
 \le e_A(I_\alpha)^{(n-1)/n}e^{1/n}.
\]
The second inequality follows by comparing coefficients of $k^{n-1}$
in $e_A(I_\alpha^k\mathfrak m)\le
(k e_A(I_\alpha)^{1/n}+e^{1/n})^n$, since the terms of degree $n$
agree. Apply this to the multiples of a rational ray, then use
\eqref{br:ray} in both dimensions and continuity to get
\[
 (n-1)!\,G'(t)\le (n!\,G(t))^{(n-1)/n}e^{1/n}
\]
on the open simplex, with $G'$ formed on the section. Averaging by
\eqref{br:simplex}, the probability means of $n!\,G$ and $(n-1)!\,G'$
are respectively $L/\binom{N-1}{n}$ and $L'/\binom{N-2}{n-1}$.
Concavity of the power $(n-1)/n$ proves the first inequality.
For the second, $I'_\alpha\subset(\mathfrak m A')^{|\alpha|}$ and
$e_{A'}(\mathfrak m A')=e$ by superficiality. Hence
$(n-1)!\,G'(t)\ge e$ on the simplex interior.
\end{proof}

Apply this result to the full Jacobian module of an isolated complete
intersection $X$ in minimal embedding dimension. Put $e=\operatorname{mult}_0X$. All positive-dimensional general linear sections have multiplicity $e$, since successive general linear forms are superficial. On a general flag write $X_i$ for the section of dimension $i$, $\mu_i=\mu(X_i)$,
$\mu_0=e-1$, $L_i=\mu_i+\mu_{i-1}$ and
$a_i=L_i/(e\binom{r+i-1}i)$ for $1\le i\le n$. Then
\begin{equation}\label{br:chain}
 1\le a_1\le a_2^{1/2}\le\cdots\le a_n^{1/n}.
\end{equation}
Indeed the full Jacobian module on $X_i$ has multiplicity $L_i$
by the module form of the L\^e--Greuel formula
(Gaffney et al., \emph{Complete intersections with isolated
singularities}, Proposition~7.4.11). More explicitly, for a general
hyperplane, the Jacobian columns tangent to it form a reduction of
the full module. To see this, let $\mathcal R$ be the graded image
algebra of the full module on $X_i$, generated by $i+r$ columns.
The projective scheme $\operatorname{Proj}\mathcal R$ is the closure
of the projective bundle of relative dimension $r-1$ over the
punctured germ. Indeed $\mathcal R$ embeds in a polynomial ring
over the reduced base, and a function vanishing on the punctured
germ vanishes on every component. Its fiber over the origin thus
has dimension at most $i+r-2$ in $\mathbb P^{i+r-1}$.
The $i+r-1$ linear combinations of the columns corresponding to
a basis of the hyperplane vanish simultaneously only at its
dual point in this projective space. A general dual point misses
the fiber. Hence the quotient of the special fiber algebra by
these linear combinations vanishes in all large degrees.
Degreewise Nakayama gives the same vanishing over the local ring,
so the finitely many lower degrees generate $\mathcal R$ over the
algebra of tangential columns. Their maximal minors have colength $L_i$ by
L\^e--Greuel, equal to the Buchsbaum--Rim multiplicity by the
parameter module theorem \cite{BR} over a Cohen--Macaulay ring. A reduction
means that the larger image algebra is finite over the smaller one.
Passing to the images modulo the hyperplane equation preserves
finiteness by taking the images of a finite set of module generators.
The smaller image there is generated by the intrinsic Jacobian
columns of $X_{i-1}$ by the chain rule. Thus for $i\ge2$ the
restricted full module has multiplicity $L_{i-1}$ by invariance
under reduction. Apply Proposition~\ref{br:flag} at successive very
general cuts. The resulting numbers are the general values since
the polar lengths are constant on a dense open set. Indeed, on
the generic flag the polar ideal contains a fixed power of the maximal
ideal, and the two finite jet ranks used in the proof of
Proposition~\ref{br:cube} preserve the length on a dense open set.
For $i=1$ the determinant of the $r$ tangential columns belongs
to $\mathfrak m^r$ and is a parameter on the curve. Its colength
is its multiplicity, at least $r e$, proving $a_1\ge1$.

\section{Consequences of the polar estimate}

\begin{proof}[Proof of Theorem~\ref{thm:polar}]
Choose the last coordinate so that \(X_{n-1}=X\cap\{x_N=0\}\)
is the first cut in the flag of \eqref{br:chain}. Take the
module \(M\) generated by the first \(N-1\) Jacobian columns
and the ideal \(D\) of their maximal minors as in
Section~\ref{sec:cart}. By the parameter module calculation above,
the Buchsbaum--Rim multiplicity of \(M\) is \(L_n\).
Since \(D\) contains a power of \(\mathfrak m\) and
\(DA^r\subset M\subset\mathfrak m A^r\), we can apply
Proposition~\ref{br:cube} with \(w=1\) on a sequence of
reductions satisfying the open conditions of Proposition~\ref{cart:prop}.
The degree \(d\) modules in \eqref{cart:untwisted} are precisely
\((T_p)_d\) and \(U_{p,d}\) in Proposition~\ref{br:cube}.
Dividing \eqref{cart:untwisted} by \(p^N\) and taking the upper
limit gives \(p_g(X)\le L_n/C_{n,r}\).
\end{proof}

Retain the notation of \eqref{br:chain}. Put
\(D_i=\binom{r+i-1}{i}\) and \(a_0=1\).
Let \(U_1,U_2,\ldots\) be independent uniform random variables on
\([0,1]\), and set \(S_j=\sum_{k=1}^j U_k\), \(T_i=2^i\mathbb E S_r^i\).
We use the two estimates
\begin{equation}\label{num:inputs}
 C_{n,r}p_g(X)\le L_n,\qquad
 1\le a_1\le a_2^{1/2}\le\cdots\le a_n^{1/n}.
\end{equation}
Since \(C_{n,r}=n!D_n/\mathbb E S_r^n\), the first bound gives
\(2^n p_g(X)\le e a_n T_n/n!\). Subtracting this from
\(\mu_n=eD_n a_n-\mu_{n-1}\) gives
\begin{equation}\label{num:basic}
 \mu_n-2^n p_g(X)\ge e(D_n-T_n/n!)a_n-\mu_{n-1}.
\end{equation}

\begin{proposition}\label{num:weak}
For \(n\ge4\), or \(n=3\) and \(r\le3\), one has
\(\mu_n>2^n p_g(X)\).
\end{proposition}
\begin{proof}
First suppose \(r=1\), and let \(f\) define \(X\).
In the smooth ambient local ring let \(J\) be the ideal of first
derivatives and \(\mathfrak m\) the maximal ideal. The Milnor number
is \(e(J)\), since the derivatives form a system of parameters.
Teissier's formula for sectional Milnor numbers \cite{Te} gives
\(\mu_{n-1}=e(J^{[n]},\mathfrak m^{[1]})\).
As \(J\subseteq\mathfrak m\), monotonicity of mixed multiplicities
gives \(\mu_{n-1}\le e(J)\). Thus \(2\mu_n\ge(n+1)!p_g(X)\).
Here \((n+1)!>2^{n+1}\) for \(n\ge3\), by induction starting at
\(4!=24\), and \(e(J)>0\).

Suppose \(r\ge2\). For the moments put \(Z=2S_r-r\).
Each summand \(2U_j-1\) has zero odd moments and second and
fourth moments \(1/3,1/5\). Independence gives
\(\mathbb EZ^2=r/3\) and
\(\mathbb EZ^4=r/5+6\binom r2/9\).
Expanding \(\mathbb E(r+Z)^i\), we get
\[
 T_3=r^3+r^2,\quad
 T_4=r^4+2r^3+r^2/3-2r/15,\quad
 T_5=r^5+10r^4/3+5r^3/3-2r^2/3 .
\]
For \(n\ge5\), one has
\begin{equation}\label{num:moment}
 T_n<\prod_{j=-1}^{n-2}(r+j).
\end{equation}
At \(n=5\) the difference of the right and left sides is
\(r(r+1)(5r^2+5r-18)/3>0\).
Integrating the derivative of \(U_i(1-U_i)S_r^n\) in \(U_i\)
and summing over \(i\) yields
\[
 \mathbb E[(S_r-r/2)S_r^n]
 =\frac n2\mathbb E\left[S_r^{n-1}\sum_i U_i(1-U_i)\right]
 \le\frac n2\left(\mathbb ES_r^n-\frac{\mathbb ES_r^{n+1}}r\right)
 \le\frac n4\mathbb ES_r^n .
\]
The first inequality uses \(\sum_i U_i^2\ge S_r^2/r\).
The second follows by taking expectations of
\((S_r-S_r')(S_r^n-(S_r')^n)\ge0\) for an independent copy \(S_r'\).
Thus \(T_{n+1}/T_n\le r+n/2<r+n-1\), proving
\eqref{num:moment} by induction. Since
\(\mu_{n-1}\le L_{n-1}\le eD_{n-1}a_n\) and
\(n!(D_n-D_{n-1})=\prod_{j=-1}^{n-2}(r+j)\),
\eqref{num:basic} is strictly positive.

For \(n=4\) let \(B=D_4-T_4/24\). Expanding \(\mu_3\) in
\eqref{num:basic} gives
\[
 \mu_4-16p_g(X)\ge
 e(Ba_4-D_3a_3+D_2a_2-ra_1+1)-1.
\]
We have \(4B-3D_3=r(2+25r+15r^2)/90>0\). Thus \(B>0\), and
\(Bx^4-D_3x^3\) is increasing for \(x\ge1\).
Taking \(x=a_3^{1/3}\), the first two terms in parentheses
are at least \(Bx^4-D_3x^3\ge B-D_3\).
Also \(D_2a_2-ra_1\ge D_2a_1^2-ra_1\ge D_2-r\),
since \(2D_2>r\). Substitution yields
\[
 \mu_4-16p_g(X)\ge e(20r^2-26r+45)/45-1>0
\]
as \(e\ge2\) and \(r\ge2\).

For \(n=3\), \(D_3-T_3/6=2D_2/3\). With \(x=\sqrt{a_2}\),
\eqref{num:basic} becomes
\[
\begin{aligned}
 \mu_3-8p_g(X)
 &\ge 1+e(2D_2a_3/3-D_2a_2+ra_1-1)\\
 &=1-e(r-2)(r-3)/6\\
 &\quad+e\left[\tfrac23D_2(a_3-x^3)
 +\tfrac13D_2(x-1)^2(2x+1)+r(a_1-1)\right].
\end{aligned}
\]
The bracket is nonnegative by \eqref{num:inputs}. This proves
the assertion for \(r=2,3\).
\end{proof}

\section{Twists of the Jacobian module in dimension three}

Let $A=\mathcal O_{X,0}$, $\dim A=3$, $N=r+3$, and let $M\subset A^r$
be generated by all columns of the Jacobian matrix. We retain
$X_i,e,L_i,a_i$ from \eqref{br:chain} and set $L_0=e$, $a_0=1$.
Choose a projective resolution $\pi:Y\to X$ which is an isomorphism
off $0$ and principalizes the maximal ideal $\mathfrak m$ and the
ideal of maximal minors. Write
\[
 \mathfrak m\mathcal O_Y=\mathcal O_Y(-D),\qquad
 F=\operatorname{im}(M\otimes_A\mathcal O_Y\longrightarrow\mathcal O_Y^r).
\]
Locally choose $r$ columns whose determinant generates the ideal of
maximal minors. Cramer's rule expresses all columns in this frame.
Thus $F$ is locally free. Put
\[
 W_{j,b}=(\operatorname{Sym}^j F)\otimes\mathcal O_Y(bD),\qquad
 V_{j,b}=H^0(Y,W_{j,b})\subseteq A[y_1,\ldots,y_r]_j
 \qquad(j\ge0,\ b\in\mathbb Z).
\]
The inclusion follows by restriction to the punctured spectrum and
normality. We use the same definitions on good reductions, writing
$\overline V_{j,b}$ for the image in
$T_j=(A_p[y_1,\ldots,y_r]/(y_1^p,\ldots,y_r^p))_j$.

\begin{proposition}\label{sv:bound}
Let $S_r$ be the sum of $r$ independent uniform random variables on
$[0,1]$, $\delta\ge0$, $d=\lfloor p\delta\rfloor$, and
$v_+=\max(v,0)$. On a sequence of good reductions with $p\to\infty$
respecting any prescribed finite list of nonempty open conditions,
\[
 \limsup_p p^{-N}\sum_{j=0}^{r(p-1)}\ell(T_j/\overline V_{j,d-j})
 \le e\,\mathbb E\left[
 \sum_{i=0}^3\frac{a_i S_r^i(S_r-\delta)^{3-i}}{i!(3-i)!}
 +\frac{(\delta-S_r)_+^3}{6}\right].
\]
\end{proposition}

\subsection{The polynomial for ordinary products}
Write $A_i=\mathcal O_{X_i,0}$, $\mathfrak m_i=\mathfrak m A_i$,
$M_i=\operatorname{im}(M\to A_i^r)$,
$P_{i,j}=A_i[y_1,\ldots,y_r]_j$, and let $B_{i,j}\subseteq P_{i,j}$
be generated by products of $j$ elements of $M_i$. By the general
flag comparison following \eqref{br:chain}, $e_{\mathrm{BR}}(M_i)=L_i$ for $i>0$.
Indeed, by induction the intrinsic module on $X_i$ is a reduction
of $M_i$. The tangential columns for the next cut reduce the intrinsic
module and hence $M_i$ by transitivity. The resulting finite extension
of image algebras remains finite on passing to the images on $X_{i-1}$,
where the tangential columns generate the intrinsic module. Set
\[
 h_i(j,u)=\ell(P_{i,j}/\mathfrak m_i^u B_{i,j})\qquad(u\ge0).
\]
For $i>0$ and all sufficiently large $u$, uniformly in $j$, we claim
\[
 h_i(j,u)-h_i(j,u-1)=h_{i-1}(j,u).
\]
To prove this, fix $i$ and put $B=\bigoplus_j B_{i,j}$,
$P=\bigoplus_j P_{i,j}$, $I=\mathfrak m_i B$.
Choose the next linear equation $z$ regular on $A_i$ and superficial
for $I$ on $B$. Indeed, in $\operatorname{gr}_I B$ avoid the finitely
many associated primes not containing the positive-degree ideal.
The initial forms of the coordinates generate that ideal, so the
required avoidance imposes finitely many proper linear exclusions.
The kernel of multiplication by the initial form of $z$ then vanishes
in high degrees, being finitely generated and killed by a power of
the positive-degree ideal.

The module $(B\cap zP)/zB$ is finite over the Noetherian ring $B$
and embeds by division by $z$ into $P/B$. Each homogeneous component
of $P/B$ has finite length over $A_i$. Applying this to finitely
many homogeneous generators shows that a fixed power of $I$ kills
$(B\cap zP)/zB$. Artin--Rees for $B\cap zP\subset B$ now gives
$I^u\cap zP\subset zB$ for large $u$. Artin--Rees for $zB\subset B$
gives $I^u\cap zB\subset zI^{u-c}$ for some fixed $c\ge1$.
If $zf\in I^u$ with $f\in I^{u-c}$, injectivity on the graded pieces
of indices $u-c,\ldots,u-2$ gives successively $f\in I^{u-1}$.
Thus $I^u\cap zP=zI^{u-1}$. Multiplication by $z$ on the two
successive quotients defining $h_i$ is injective, with cokernel the
quotient defining $h_{i-1}(j,u)$.

For the finitely many smaller positive $u$, the difference is
nonnegative by inclusion and at most $h_{i-1}(j,u)$ by the cokernel
calculation. This is $O((1+j)^{r+i-2})$, since for some $c_0$ one has
$\mathfrak m^{c_0}A^r\subseteq M$, and hence
$\mathfrak m_{i-1}^{u+c_0j}P_{i-1,j}\subseteq
\mathfrak m_{i-1}^u B_{i-1,j}$. In dimension zero, $B_{0,j}=0$
for all sufficiently large $j$, independently of $u$, because $M_0\subseteq\mathfrak m_0 A_0^r$, so
$h_0(j,u)=e\binom{r+j-1}{r-1}$. For $i>0$ the leading term of
$h_i(j,0)$ is $L_i j^{r+i-1}/(r+i-1)!$ by Buchsbaum--Rim theory.
Summing the differences three times, using
$\sum_{t=1}^u t^k=u^{k+1}/(k+1)+O((1+u)^k)$ at each step, gives, for all sufficiently large $j$ and all $u\ge0$,
\begin{equation}\label{sv:products}
 h_3(j,u)=\sum_{i=0}^3
 \frac{L_i j^{r+i-1}u^{3-i}}{(r+i-1)!(3-i)!}
 +O((1+j+u)^{N-2}).
\end{equation}

\subsection{Continuation to arbitrary twists}
For sheaves whose cohomology in degree $k$ is supported over $0$,
write $h^k$ for its length. Put
\[
 Q(j,b)=\ell(P_{3,j}/V_{j,b})+h^1(Y,W_{j,b})-h^2(Y,W_{j,b}).
\]
The higher direct images vanish above degree two by the fiber dimension
bound. The restriction sequence to the full Cartier divisor $D$ gives
\[
 Q(j,b)-Q(j,b-1)=-\chi(D,W_{j,b}|_D).
\]
By the projective bundle formula the Euler characteristic on the right
is that of $\mathcal O(j)\otimes\mathcal O(bD)$ on
$\mathbb P_D(F|_D)$, with the second factor pulled back and with
the quotient convention for projective bundles. The Euler polynomial
theorem for line bundles on a projective scheme gives a polynomial in
$j,b$ of total degree at most $2+r-1=N-2$ for all $j\ge0$ and all
integers $b$.

We compare $Q(j,-u)$ with \eqref{sv:products}. On $\mathbb P_Y(F)$
the columns and the generators of $\mathfrak m$ define a projective
map $f$ to its scheme-theoretic image $Z$ in the product of two
projective spaces over $\operatorname{Spec}A$. The two hyperplane
bundles pull back to $\mathcal O(1)$ and the pullback of
$\mathcal O_Y(-D)$. Away from $0$, the first map is the closed
immersion associated to a surjection onto a free module and the
second is a graph, so $f$ is an isomorphism there. In particular
$f_*\mathcal O/\mathcal O_Z$ and $R^k f_*\mathcal O$ for $k>0$
have support over $0$ of dimension at most $N-2$, as $Z$ is integral
of dimension $N-1$ and its closed fiber is proper in $Z$.

For $j,u$ both sufficiently large, these fixed coherent sheaves,
$\mathcal O_Z$, and the ideal sheaf of $Z$ in the product have
vanishing higher cohomology after twisting by $(j,u)$. Indeed,
on the product resolve each through more steps than its cohomological
dimension by sums of twists of the structure sheaf, using the ample
diagonal bundle to generate each successive kernel after twisting.
The projective space formulas and dimension shifting give the assertion.
The sections of the sheaves supported over $0$ have lengths
$O((1+j+u)^{N-2})$ by the Euler polynomial theorem on the projective
scheme over an Artinian thickening of $0$ supporting them.
The image of $H^0(Z,\mathcal O_Z(j,u))$ in $P_{3,j}$ is exactly
$\mathfrak m^u B_{3,j}$, since the ambient polynomials surject onto
these sections and their pullbacks are the indicated products on
the punctured spectrum. Leray and the projective bundle formula give
\[
 Q(j,-u)=h_3(j,u)+O((1+j+u)^{N-2}),\qquad
 h^2(Y,W_{j,-u})=O((1+j+u)^{N-2}).
\]
Using only the map given by the columns gives the identical comparison
at $u=0$. In that case the corrections to $h_3(j,0)$ are eventually
polynomial in $j$ by the ordinary Hilbert polynomial, hence so is
$Q(j,0)$. The same single map with a fixed sheaf twist $-uD$ bounds
$h^2$ for the remaining finitely many $u>0$, since the higher direct
images are again supported over $0$.

Summing the polynomial difference of $Q$ shows that $Q(j,b)$ is
polynomial of total degree at most $N-1$ for $j$ large and every
integer $b$. Its leading homogeneous part is determined on the open
cone $j>0,\ b<0$ by \eqref{sv:products}, with $u=-b$.
For $b>0$ the restriction sequences give
\[
 h^2(Y,W_{j,b})\le h^2(Y,W_{j,0})+
 \binom{r+j-1}{r-1}\sum_{t=1}^b h^2(D,\mathcal O_D(tD)).
\]
Indeed, choose as many general generating sections of
$\operatorname{Sym}^j F$ as its rank. The determinant is invertible
at every generic point of $D$, including its scheme multiplicity.
The cokernel on $D$ has dimension at most one, so the map on second
cohomology is surjective after each twist. By duality on the
Gorenstein surface $D$,
\[
 h^2(D,\mathcal O_D(tD))=h^0(D,\omega_D(-tD))
 =e t^2/2+O(t+1).
\]
For the second equality let $\rho:Y\to\operatorname{Bl}_0X$ be the induced morphism and let $E_0$ be the exceptional Cartier divisor on the blowup. The projection formula gives
\[
 \rho_*[D]=\rho_*(\rho^*E_0\cdot[Y])=E_0\cdot[\operatorname{Bl}_0 X]=[E_0].
\]
Push forward to the exceptional divisor of
$\operatorname{Bl}_0 X$ and use its hyperplane bundle. The
two-dimensional cycle of the pushforward is the exceptional cycle
with scheme multiplicities, by the projection formula for the
Cartier exceptional divisor and the generic rank one of $\omega_D$.
Its degree is $e$ by the Hilbert polynomial of
$\operatorname{gr}_{\mathfrak m}A$. Consequently, dropping $-h^1$ in
the expression for the length, we obtain for all sufficiently large $j$ and every integer $b$
\begin{equation}\label{sv:ordinary}
 \ell(P_{3,j}/V_{j,b})\le
 \frac{e j^{r-1}}{(r-1)!}
 \left(\sum_{i=0}^3\frac{a_i j^i(-b)^{3-i}}{i!(3-i)!}
 +\frac{b_+^3}{6}\right)+O((1+j+|b|)^{N-2}).
\end{equation}

\subsection{Passage to the truncated powers}
\begin{proof}[Proof of Proposition \ref{sv:bound}]
For $\alpha\in\mathbb N^r$, let $I_{\alpha,b}$ be the ideal of
coefficients at $y^\alpha$ of sections in $V_{|\alpha|,b}$ whose
larger monomials in a fixed multiplicative order have zero coefficient.
Products of sections and the containment $\mathfrak m^{c_0}A^r\subset M$
give
\[
 I_{\alpha,b}I_{\gamma,t}\subseteq I_{\alpha+\gamma,b+t},
 \qquad \mathfrak m^{c_0|\alpha|+(-b)_+}\subseteq I_{\alpha,b}.
\]
The graded-family volume theorem and the ideal Minkowski inequality
used for the ordinary products give a convex function homogeneous of degree three,
\[
 g(\alpha,b)=\lim_{k\to\infty}k^{-3}\ell(A/I_{k\alpha,kb})
 =\lim_{k\to\infty}\frac{e(I_{k\alpha,kb})}{6k^3}.
\]
We assign multiplicity zero to the unit ideal. If $I_{m\alpha,mb}=A$ for some $m>0$, the
inclusions for products bound the lengths and multiplicities by
those for indices $0,\ldots,m-1$ on the ray, proving both limits
are zero. Otherwise the ideals of positive index are primary.
The cube argument extends $g$ from rational points by continuity
on $x_i>0,\ v\in\mathbb R$, since $g^{1/3}$ is subadditive and
locally bounded by the displayed power containment.

More explicitly, if $\gamma\ge\alpha$ coordinatewise, then
\[
 I_{\gamma,t}\supseteq
 \mathfrak m^{c_0|\gamma-\alpha|+|t-b|} I_{\alpha,b}.
\]
On indices of size $O(k)$, multiplying by $\mathfrak m^h$ with
$h=O(k)$ increases colength by $O(h(k+1)^2)$, by the successive
parameter cokernel bound \eqref{br:error}. Thus if
$(\alpha_k,b_k)/k\to(x,v)$ with $x_i>0$, comparison with integer
multiples of rational approximants $(u,w)$ having $u_i<x_i$ gives
an upper bound for the normalized upper limit of
$g(u,w)+O(\sum_i|x_i-u_i|+|v-w|)$. Approximants with $u_i>x_i$
give the lower bound with the opposite error. This proves convergence
to $g(x,v)$.

Filtering by increasing monomials gives
$\ell(P_{3,j}/V_{j,b})=\sum_{|\alpha|=j}\ell(A/I_{\alpha,b})$.
For $j/k\to s>0$, $b/k\to v$, divide \eqref{sv:ordinary} by
$k^3\binom{r+j-1}{r-1}$ and take the limit. The normalized lattice
points $\alpha/j$ are equidistributed on the probability simplex
$\Delta=\{t_i\ge0,\ \sum t_i=1\}$ with uniform probability measure
$d\nu$. The power containment bounds the summands after normalization,
and convergence is uniform on compact subsets of the interior by
the sequential criterion just proved. Hence
\[
 \int_\Delta g(st,v)\,d\nu(t)
 \le e\left(\sum_{i=0}^3\frac{a_i s^i(-v)^{3-i}}{i!(3-i)!}
 +\frac{v_+^3}{6}\right).
\]

For each fixed $(\beta,l)$ take a parameter reduction of
$I_{\beta,l}$ and choose witnessing sections for its generators,
or a section witnessing $1$ for a unit ideal. Each finite list of
such sections spreads out, including the vanishing of the larger
coefficients, by using a finite affine cover and the gluing equations.
Choose good reductions diagonally as in the cube argument, preserving
the parameter colengths. For $u=\beta/a$, $w=l/a$, $a>0$ integral,
$0<u_i<x_i$, apply the comparison above on the fibers to
$\lfloor p/(am)\rfloor$ copies of the fixed index $(m\beta,ml)$.
For $(\alpha_p,b_p)/p\to(x,v)$ it gives
\[
 \limsup_p p^{-3}\ell(A_p/I^{(p)}_{\alpha_p,b_p})
 \le\frac{e(I_{m\beta,ml})}{6(am)^3}
 +O\left(\sum_i|x_i-u_i|+|v-w|\right).
\]
Indeed, write $k=\lfloor p/(am)\rfloor$ and
$J_p=I^{(p)}_{km\beta,kml}$. First apply \eqref{br:error}
to $J_p$, which contains $\mathfrak m_p^{km(c_0|\beta|+(-l)_+)}$,
with the additional exponent $c_0|\alpha_p-km\beta|+|b_p-kml|$.
The constant is uniform for approximants in a fixed compact
neighborhood, since we preserve the length of a fixed system of
parameters of $A$. Next $J_p$ contains the $k$th power of the
specialized parameter reduction, by the product rule for witnesses.
This power has colength $e(I_{m\beta,ml})\binom{k+2}{3}$
by Cohen--Macaulayness. A unit witness contributes zero.
Let $m$ tend to infinity, then
$(u,w)$ tend to $(x,v)$.

Every surviving monomial retains its coefficient witnesses upon
truncation. Summing their colengths therefore bounds the desired
length from above. Taking $\alpha_i=\lfloor p x_i\rfloor$,
$b_p=d-|\alpha|$ and using the uniform power containment and reverse
Fatou bounds the upper limit by
$\int_{[0,1]^r}g(x,\delta-|x|)\,dx$.
Conditioned on $|x|=s$, the direction $x/s$ has the uniform simplex
law restricted to $\max_i t_i\le1/s$. Permutation averaging
$g(st,\delta-s)$ preserves both means and gives a symmetric convex
function of $t$. The simplex comparison in the proof of
Proposition~\ref{br:cube} thus
bounds its restricted mean by its full mean. The preceding integral
inequality at $v=\delta-s$ and integration against the law of $S_r$
prove the result.
\end{proof}

\section{Lifting symbols in dimension three}\label{sec:loglift}

Let $n=3$, $r\ge 2$, and $N=r+3$. We work over a smooth affine
neighborhood of the origin in $\mathbb A^N$ and take stalks at the origin
after pushforward. Write $S$ for the ambient local ring, $I=(f_1,\ldots,f_r)$,
$A=S/I$, and $\omega$ for the residue of
$dx_1\wedge\cdots\wedge dx_N/\prod_a f_a$.
Let $B$ be the blowup of the ambient neighborhood at the origin,
$E$ its exceptional divisor and $Z$ the strict transform of $X$.
Take a resolution $\pi:Y\to Z\subset B$ as in the definition of $H_X$,
principalizing also the ideal $J$ of maximal minors of the full Jacobian.
Write $D=\pi^*E$, and let $F$ be the image in $\mathcal O_Y^r$ of all
the Jacobian columns. A set of $r$ columns whose determinant generates
$J\mathcal O_Y$ is a frame for $F$ by Cramer's rule. Put
\[
 V_{j,b}=H^0(Y,\operatorname{Sym}^j F(bD))\ \subset\ A[y_1,\ldots,y_r]_j .
\]
The inclusion follows by restriction to the punctured spectrum and normality.
In characteristic $p$ write $T_j=(A[y_1,\ldots,y_r]/(y_1^p,\ldots,y_r^p))_j$
and use a bar for projection to $T_j$. All spaces in a length involving
$T_j$ are formed on the reduced model in characteristic $p$.
Let $S_m$ denote a sum of $m$ independent uniform random variables on $[0,1]$,
and put $u_+=\max(u,0)$.

\begin{proposition}\label{prop:loglift}
For fixed $\delta\ge0$ put $d=\lfloor p\delta\rfloor$ and $l=r(p-1)$.
Along any sequence of good reductions of the fixed data below with
$p\to\infty$, we have
\begin{equation}\label{eq:loglift}
\begin{aligned}
 \mathbb E H_X(S_N-\delta)
 &\le \liminf_{p\to\infty}p^{-N}
       \sum_{j=0}^l \ell(T_j/\overline V_{j,d-j})\\
 &\quad+\frac{L_1}2\mathbb E(\delta-S_{r+1})_+^2
      +\frac e6\mathbb E(\delta-1-S_r)_+^3 .
\end{aligned}
\end{equation}
Here $e$ is the multiplicity of $X$ and $L_1=\mu_1+e-1$.
\end{proposition}

\subsection{The logarithmic lattice}
Let $U=B\setminus E$, let $i:X^\circ\hookrightarrow U$ be the inclusion of the punctured complete intersection, a closed immersion of smooth varieties, and let
$\iota:U\hookrightarrow B$. In characteristic zero consider the right
differential module $i_+\omega_{X^\circ}$. Locally it consists of top
forms on $X^\circ$ times ambient operators with the tangential
integration by parts relations. In coordinates with normal coordinates
$f_a$ this gives the free sum over normal derivative monomials with
coefficients in $\omega_{X^\circ}$. In particular the symbol of right
multiplication by $\partial_{x_b}$ acts by
$\sum_a(\partial_{x_b}f_a)y_a$.

Let $\mathcal L=(J\mathcal O_Z)\omega$ in the localization along $E$.
Each generating form $\Delta\omega$ for a maximal minor $\Delta$ is,
up to sign, the wedge of the three complementary coordinate
differentials. It is regular on $Y$. Write $\mathcal D$ for the algebra
generated by functions and vector fields tangent to $E$. Set
\[
 \mathcal N=\mathcal L\mathcal D\subset\iota_*i_+\omega_{X^\circ},
 \qquad \mathcal N_j=\mathcal L\mathcal D_{\le j},
 \qquad G_j=(\mathcal N_j/\mathcal N_{j-1})(jE).
\]
Negative indices give zero. The direct image here is algebraic.
On the chart $t=x_N$, $u_b=x_b/t$ for $b<N$, the fields $t\partial_{x_b}$
are $\partial_{u_b}$ for $b<N$ and
$t\partial_t-\sum_{b<N}u_b\partial_{u_b}$ for $b=N$.
Thus the logarithmic tangent bundle is $\mathcal O_B(-E)\otimes V$,
where $V$ is the space of constant ambient vector fields. The
Poincar\'e--Birkhoff--Witt theorem gives the symmetric algebra of this
bundle as $\operatorname{gr}\mathcal D$. In particular $\mathcal D$ is
locally Noetherian, the filtration of $\mathcal N$ is good, and
$G=\bigoplus_jG_j$ is finite over $\mathcal O_B\otimes\operatorname{Sym}V$.

The direct image on $U$ has regular holonomic extension across $E$:
one can take the intersection cohomology module on $Z$ and localize
along $E$. The lattice $\mathcal N$ restricts to the full direct image off $E$
since $J$ is a unit there. Its inclusion in the meromorphic extension
becomes an equality upon inverting a local equation of $E$:
both localized modules are the direct image on the corresponding
principal open set, regarded as modules over the localized ring.
Ginsburg's logarithmic characteristic cycle
formula \cite[Theorem 1.6]{Wu} therefore identifies
its logarithmic cycle with the closure of $T^*_{X^\circ}U$ with
multiplicity one. Indeed the open cycle follows from the normal
derivative description. Conversion to left modules locally sends a
field $v$ to $-v-\operatorname{div}(v)$ and preserves the logarithmic
order filtration up to the sign on symbols. Analytification preserves
the associated graded by flatness. The degree-dependent twist defining
$G$ just trivializes the common line factor in the logarithmic fields.
Consequently the submodule $W$ of $G$ killed locally by powers of the
equation of $E$ has affine support of dimension at most $N-1$:
its support lies over $E$ and the sole top component meets $U$.
It is killed by a fixed power of the ideal of $E$ by finite generation.

Let $M_Z$ be the image of the Jacobian columns on $Z$, and write
$R_j(M_Z)$ for the module of their degree $j$ products in
$\mathcal O_Z[y_1,\ldots,y_r]$. Restriction to $U$ gives
\[
 G_j/W_j=(J\mathcal O_Z)R_j(M_Z)
       \ \subseteq\ \pi_*\operatorname{Sym}^j F .
\]
Indeed the generators in logarithmic order $j$ have the common
factor $t^j$ in their symbol, canceled by the twist $jE$.
The kernel is precisely the kernel of localization at $t$.
The direct sum of the targets is finite over
$\mathcal O_B\otimes\operatorname{Sym}V$. In the convention
$\rho_*\mathcal O_{\mathbb P_Y(F)}(j)=\operatorname{Sym}^j F$,
the column generators give a proper map
$\phi:\mathbb P_Y(F)\to B\times\mathbb P^{N-1}$
pulling the symbol line bundle back to $\mathcal O(1)$.
The assertion follows by relative Serre applied to
$\phi_*\mathcal O_{\mathbb P_Y(F)}$. Its support is the projectivized
conormal closure since the map is an isomorphism onto the conormal
over $U$ and the source is irreducible. The graded cokernel $Q$
therefore has projective support of dimension at most $N-2$, lying
over $E$.

\subsection{Reduction and the comparison error}
We specify how the preceding conclusions persist after reduction.
Use the enveloping algebra of the logarithmic tangent Lie algebroid
over the model. Its order filtration has the same polynomial associated
graded by the local frames above. Spread the finitely presented graded
Rees module $\bigoplus_j\mathcal N_j h^j$ and its gluing maps on a finite
affine cover over a finitely generated integral $\mathbb Z$-algebra.
Locally the Rees algebra, filtered by the number of factors $hv$ with
$v$ a logarithmic field and with $h$ of filtration degree zero, has
polynomial associated graded over the base chart with $h$ adjoined.
It is Noetherian. A finite module over it becomes flat over the
coefficient base after shrinking: apply generic freeness to a good
associated graded and use successive extensions and filtered unions.
In particular the kernel of $h$ vanishes after shrinking by finite
generation and its cokernel becomes flat over the base. This gives
injectivity of $h$ on each good fiber. Specializing $h=1$ thus gives
the filtered module on that fiber, with graded module obtained at
$h=0$. More precisely, the map to the specialization at $h=1$
is injective on each homogeneous piece: a homogeneous element
in the kernel is killed by some power of $h$, by comparing degrees
in a multiple of $h-1$. The inclusions of successive pieces are
therefore multiplication by $h$, and their quotients are the pieces
of the specialization at zero. We spread the degree-zero generators
$\Delta\omega$ together with these presentations. They continue to
generate the filtered module in the indicated orders since the
Rees presentation is generated in degree zero. On $U$ the isomorphism
with the normal derivative presentation and its inverse are determined
on finite sets of generators. Their defining relations and the two
composition identities spread after one further localization.
Thus local expressions in the generators still have their prescribed
restrictions on $U$, even if a fiber acquires sections supported on $E$.

Spread the graded symbol sequence with kernel $W$ by generic flatness.
Multiplication by $t$ stays injective on $G/W$ after shrinking by
applying generic flatness to its cokernel. Hence $G/W$ in each fiber
is still identified by localization with the module generated by the
specified products. The target $\bigoplus_j\pi_*\operatorname{Sym}^j F$
also commutes with good reduction. Indeed proper generic base change
applies first to the fixed sheaf $\phi_*\mathcal O_{\mathbb P_Y(F)}$.
For projection to $B$, the comparison with its graded module holds in
all sufficiently large degrees uniformly: locally over $B$ take a
graded free resolution through more than $N+1$ steps, spreading these
steps with exactness preserved by generic flatness. After twisting,
the line bundles in these steps are acyclic in positive degrees,
and dimension shifting gives the comparison in every such degree.
The remaining finitely many degrees use proper generic base change
directly. Thus the inclusion of graded modules and its cokernel $Q$
spread as well.

For $0\le j\le rp$, $|b|=O(p)$, and fixed $a\ge0$, we have
\begin{equation}\label{eq:verticalgrowth}
 h^a(B,W_j(bE))+h^a(B,Q_j(bE))=O(p^{N-2}).
\end{equation}
In large degrees the same relative Serre argument computes each group
on a fixed projective support of dimension at most $N-2$ with the
symbol and exceptional twists $j,b$. Both modules are supported on a
fixed thickening over $E$. In bounded degrees the supports on $B$ lie
in $Z\cap E$, of dimension two. For a coherent sheaf of support dimension
$m$ and finitely many fixed line bundles the bound for twists of
absolute size $O(p)$ is $O(p^m)$. To see this, express the bundles
as differences of very ample bundles, choose sections avoiding associated
points, and change the twists one unit at a time starting at zero.
Each change costs at most cohomology on the corresponding hyperplane
section by the long exact sequence. Induction on $m$ and $O(p)$
changes give the bound, starting with length in dimension zero.
All chosen sections, sequences and initial cohomology bounds persist
after shrinking the base. Applying \eqref{eq:verticalgrowth} to
$H^0(Q_j(bE))$ and $H^1(W_j(bE))$ shows that the image of
$H^0(B,G_j(bE))$ in $V_{j,b}$ has codimension $O(p^{N-2})$.
Projection to $T_j$ can only decrease this codimension.

\subsection{Cartier evaluation}
In characteristic $p$ the enveloping algebra used above is the
crystalline operator algebra. On $U$ define
\[
 \Phi(\theta P)(g)=C_{X^\circ}\bigl(\theta\,i^*(Pg)\bigr),
\]
where $C_{X^\circ}$ is Cartier on top forms. Tangential integration
by parts holds since the Lie derivative of a top form is exact
and Cartier kills exact forms. The functional is additive in $g$
and multiplication of $g$ by $a^p$ multiplies the value by $i^*a$.
Right multiplication of the source by $a$ replaces $g$ by $ag$.
The ambient trace pairing identifies such functionals with
$S/I^{[p]}$ on the punctured neighborhood: the element
$\sum_{\beta}x^\beta c_\beta^p$ acts by multiplying $g$, taking the
coefficient of the top Frobenius monomial by Cartier, reducing modulo
$I$, and multiplying by $\omega$. Indeed testing on
$x^{\mathbf q_N-\beta}$ recovers $\bar c_\beta\omega$, with $\mathbf q_N$
the constant vector $p-1$ and $0\le\beta\le\mathbf q_N$.
In recovering the representative one raises each recovered coefficient
to the $p$th power, canceling the inverse Frobenius on scalars.
In particular $\Phi$ is linear for the ordinary right action of
functions on the representatives. For glued functionals every coefficient extends
across $0$ by normality.

Filter $S/I^{[p]}$ by the images of $I^{l-j}$ for $0\le j\le l$.
The $j$th graded piece is $T_j$ with $y^\gamma$ represented by
$\gamma! f^{\mathbf q_r-\gamma}$ for $|\gamma|=j$,
$0\le\gamma\le\mathbf q_r$. This is the complementary monomial basis
of the regular sequence filtration. On the smooth locus the order-zero
form $a\omega$ represents $a(\prod f_i)^{p-1}$ by the residue identity
for Cartier. Indeed, lift $a$ and multiply the ambient volume form by
$ag/\prod f_i$. Its iterated logarithmic residue is $ag\omega$.
Cartier commutes with this residue, as is seen in local coordinates
starting with the $f_i$: a normal exponent contributes to the residue
after Cartier precisely when its original value was $-1$. Moving the
factor $(\prod f_i)^{-p}$ outside Cartier gives a factor
$(\prod f_i)^{-1}$, leaving $ag(\prod f_i)^{p-1}$ inside the
ambient trace. Acting on the right by an ambient constant derivative
amounts to negative differentiation of the representative, by
integration by parts in the ambient trace. Differentiating the factor
$f_i^{p-1-\gamma_i}$ with the minus sign gives the scalar
$\gamma_i+1$ in the field. Derivatives on the coefficient have lower
filtration order. Thus evaluation has filtered order at most $j$ on
$\mathcal N_j$, and its symbol is substitution of the Jacobian columns
followed by projection to $T_j$. Both assertions extend to glued
evaluations: test the higher graded pieces successively, using that
each is free over $A$.

A section of $\mathcal N_j(dE)$ is locally a sum of terms
$\theta P t^{-d}$, with $t^{-d}$ on the right. For $g=x^\alpha$,
the order of $P(t^{-d}g)$ along $E$ is at least $|\alpha|-d$
since logarithmic vector fields preserve all integral powers of $t$.
For a component of $D$ of multiplicity $b$, pull back the form to
$Y$ and use regularity of $\theta$. Cartier yields order at least
$\lfloor (|\alpha|-d)b/p\rfloor$: factor off the $p$th power of a
local parameter to this rounded exponent before applying Cartier.
Consequently, if these local evaluations glue, their representative
lies in $K_{d+2}/I^{[p]}$ with $K$ as in \eqref{cart:limit},
since $n-1=2$.

\subsection{The filtered Koszul complex}
Choose $r+1$ general constant directions $v_i$ before reduction.
For $0\le j\le l$ form the complex
\[
 (\mathcal C_{\le j})^{-k}
  =\mathcal N_{j-kp}((d-kp)E)\otimes\bigwedge^k\mathbf k^{r+1}
  \qquad(0\le k\le r+1)
\]
over a good residue field $\mathbf k$, with Koszul differential
given by right multiplication by $\partial_{v_i}^p$ off $E$.
In local frames this is multiplication by $t^p\partial_{v_i}^p$.
For a constant direction $v$, put $a=\partial_v t$, a constant.
The commutation rule gives by induction
\[
 t^p\partial_v^p=\prod_{m=0}^{p-1}(t\partial_v-ma)
      =(t\partial_v)^p-a^{p-1}t\partial_v .
\]
This belongs to the logarithmic algebra and is central, as may
be checked after inverting $t$ by injectivity of localization
from the polynomial associated graded. A change of equation to
$ut$ multiplies this operator by $u^p$, the transition factor
for the difference of twists. In fact $m t^{kp-d}$ maps to $m(t^p\partial_v^p)t^{(k-1)p-d}$. Replacing $t$ by $ut$ multiplies the coefficient $m$ by $u^{d-kp}$, and $u^{d-kp}u^p=u^{d-(k-1)p}$. This defines the differential
globally. Its image in degree zero is killed by $\Phi$ because
$\partial_v^p$ acts by zero on ordinary functions. Indeed it is
a derivation by the binomial formula, annihilates all the ambient
coordinates, and hence vanishes on every localization. The central
operators commute, so the Koszul differential squares to zero also
on sections supported over $E$.
With $\mathcal C_{\le-1}=0$, the successive quotients are
$\mathcal K_j((d-j)E)$, where
\[
 \mathcal K_j^{-k}=G_{j-kp}\otimes\bigwedge^k\mathbf k^{r+1}
\]
with Koszul differential on the $p$th powers of the linear symbols
of the $v_i$. Indeed $(d-kp)-(j-kp)=d-j$ in every term.

\begin{proof}[Proof of Proposition~\ref{prop:loglift}]
Write $\delta_j$ for the connecting map from
$\mathbb H^0(B,\mathcal K_j((d-j)E))$ to
$\mathbb H^1(B,\mathcal C_{\le j-1})$. The degree-one groups have
finite length: away from the origin the base map is an isomorphism
and the complexes have no positive terms. Exactness gives
\[
\begin{aligned}
 \dim\operatorname{im}\delta_j
 &\le \dim\mathbb H^1(B,\mathcal C_{\le j-1})
    -\dim\mathbb H^1(B,\mathcal C_{\le j})\\
 &\quad+\dim\mathbb H^1(B,\mathcal K_j((d-j)E)).
\end{aligned}
\]
A global section of $G_j((d-j)E)$ defines a degree-zero
hypercohomology class. If this class is in $\ker\delta_j$, it lifts
to a class of $\mathcal C_{\le j}$. Represent the latter by a total
cocycle on an affine \v Cech cover. Its local degree-zero terms
differ on overlaps by central boundaries, so their evaluations
glue. Their top symbols agree with the given section up to graded
Koszul boundaries, which project to zero in $T_j$ since every
$p$th power of a linear form in the $y_a$ vanishes there. Thus
the projected section belongs to the initial module of
$K_{d+2}/I^{[p]}$ in layer $j$. The codimension lost by restricting
to these sections is at most $\dim\operatorname{im}\delta_j$,
even when the space of sections itself has infinite dimension.

Summing over the filtration and using \eqref{eq:verticalgrowth},
the connecting-map contributions telescope to give
\[
\begin{aligned}
 \ell_S(S/K_{d+2})
 &\le\sum_{j=0}^l\ell_A(T_j/\overline V_{j,d-j})\\
 &\quad+\sum_{j=0}^l\dim\mathbb H^1(B,\mathcal K_j((d-j)E))
       +O(p^{N-1}).
\end{aligned}
\]
Divide by $p^N$ and apply \eqref{cart:limit} and
Lemma~\ref{lem:flagcost} below.
\end{proof}

\subsection{Two sections of the exceptional divisor}

Retain the notation of Proposition~\ref{prop:loglift}. Write $A_0$ for the smooth affine ambient neighborhood. Let $C\subset B\times\mathbb P^{N-1}$ be the closure of the projectivized conormal bundle of $X^\circ$, using the ambient coordinates to trivialize the cotangent bundle. By the projectivization of a graded module we mean its associated sheaf on $B\times\mathbb P^{N-1}$, obtained by sheafification in the symbol variables.

\begin{lemma}\label{lem:flagcost}
Let $G$ be a coherent nonnegatively graded module over $\mathcal O_B[\xi_1,\ldots,\xi_N]$, with $\deg\xi_i=1$. Assume that its projectivization has dimension $N-1$ and top cycle $[C]$, and that off $E$ its base support lies over $X$. Choose general linear forms $v_1,\ldots,v_{r+1}$ in the symbols $\xi_i$. On good reductions to characteristic $p$ write
\[
 \mathcal K_j=K^\bullet(v_1^p,\ldots,v_{r+1}^p;G)_j,
 \qquad \mathcal K_j^{-k}=G_{j-kp}^{\oplus\binom{r+1}{k}},
\]
with $G_l=0$ for $l<0$. For $\delta\ge0$ set $d=\lfloor p\delta\rfloor$. If $S_m$ denotes a sum of $m$ independent uniform variables on $[0,1]$ and $x_+=\max(x,0)$, then
\[
 \limsup_{p\to\infty}p^{-N}\sum_{j=0}^{r(p-1)}
 \dim\mathbb H^1(B,\mathcal K_j((d-j)E))
 \le \frac{L_1}{2}\mathbb E(\delta-S_{r+1})_+^2
 +\frac e6\mathbb E(\delta-1-S_r)_+^3 .
\]
\end{lemma}

\begin{proof}
We first work with the quotient of $G$ by the graded submodule killed locally by a power of the equation of $E$, denoting this quotient again by $G$. Its projectivized top cycle is unchanged. Its base support is contained in the strict transform of $X$, since multiplication by a local equation of $E$ is injective. Choose general members $H,H'$ of the angular linear system $|\mathcal O_B(-E)|$ given by the coordinate directions and set
\[
 W=E\cap H,\qquad P=E\cap H\cap H'.
\]
The successive divisor restrictions to $E,W,P$ have exact restriction sequences in every symbol degree. Indeed, after the first cut each further equation can be chosen outside all associated primes of the preceding restricted module on a finite affine cover. There are finitely many primes because the whole graded module is coherent over the symbol algebra. The system is generated at every point. The cuts are also proper on the projectivized support.

We compute the degrees of the two restricted cycles with respect to the symbol hyperplane class $\zeta$. Take a resolution $Y$ of the strict transform, an isomorphism off $E$, principalizing the ideal $J$ of maximal minors of the Jacobian matrix. Write $D=E|_Y$ for the pullback and $J\mathcal O_Y=\mathcal O_Y(-D_J)$. The image $F$ of the Jacobian columns in $\mathcal O_Y^r$ is locally free. Indeed, wherever one minor generates $J\mathcal O_Y$, the corresponding columns form a basis by Cramer's rule. Thus $\det F=\mathcal O_Y(-D_J)$. With the convention $\pi_*\mathcal O_{\mathbb P_Y(F)}(l)=\operatorname{Sym}^l F$ for $l\ge0$, the columns give a proper map $\mathbb P_Y(F)\to C$, an isomorphism over the smooth punctured germ. The pullback of $\zeta$ is the tautological class. The projection formula and the projective bundle formula give
\begin{align*}
 \int_C E H\zeta^r
 &=\int_Y D(-D)c_1(F)=\int_Y D^2D_J=L_1,\\
 \int_C E H H'\zeta^{r-1}
 &=\int_Y D(-D)^2=e .
\end{align*}
All products involving exceptional cycles are taken on their proper supports. To see the last equalities, two angular cuts on $Y$ give the normalization of a general curve section. In fact Bertini gives smoothness and the cuts meet the exceptional locus in a finite scheme, since each exceptional surface maps either to a surface or to an image missed by the two cuts. The resulting proper birational map to the curve is finite. The sum of the orders of the maximal ideal on the branches is $e$, by taking a further general linear form. By the Jacobian reduction along a general flag, the full Jacobian on each branch has the same image over its discrete valuation ring as a tangential parameter reduction on the curve. Indeed integral dependence of modules persists under pullback, and a full-rank lattice over a discrete valuation ring is integrally closed, as follows by diagonalizing it. The sum of the orders of the parameter determinant is its colength on the curve. This follows by comparing multiplication by that determinant on the curve ring and its normalization, since the kernel and cokernel on their finite-length difference have equal lengths. The L\^e--Greuel formula gives the colength $\mu_1+e-1$.

The same two degrees compute the leading intersection numbers for the restrictions of the projectivization of $G$ to $W$ and $P$. Indeed, the divisor equations are successive nonzerodivisors on the sheaf, and all three intersections are proper on its top cycle. Thus the top cycles of the restrictions are obtained by intersecting $[C]$ with the corresponding Cartier divisors, including their scheme multiplicities.

Choose an integer $a>0$ such that for every $l$ and every $b\ge a$ the sheaf $G_l(-bE)$ and its restrictions to $E,W,P$ have vanishing higher cohomology. For simultaneous vanishing in $l$, view the whole module as a coherent sheaf on $B\times\mathbb A^N_{\xi}$ over the affine scheme $A_0\times\mathbb A^N_{\xi}$ and apply relative Serre vanishing to $\mathcal O_B(-E)$. The projection to $B$ is affine, and cohomology on $B$ commutes with direct sums by a finite affine \v Cech cover. The same argument applies to each restriction.

Over the ground field $k$ define
\[
 U=\bigoplus_l H^0(W,G_l(-aE)|_W),\qquad
 V=\bigoplus_l H^0(P,G_l(-aE)|_P).
\]
They are finite graded $k[\xi_1,\ldots,\xi_N]$-modules by proper pushforward to symbol space. For $l$ large the graded piece of each restricted sheaf agrees with the direct image of the corresponding projectivization twisted by $l\zeta$, and higher direct images vanish by relative Serre vanishing. Thus the Hilbert functions of $U,V$ agree in large degrees with the Euler characteristics of these projective twists. By the leading term formula for the Euler polynomial, the two intersections just computed give the coefficients $L_1/r!$ and $e/(r-1)!$ in degrees $r$ and $r-1$. Fixed invertible twists leave the top cycles unchanged. Linear Noether normalization therefore makes $U$ finite of rank $L_1$ over $k[v_1,\ldots,v_{r+1}]$ and $V$ finite of rank $e$ over $k[v_1,\ldots,v_r]$. The two conditions are nonempty open conditions on the same ordered tuple.

All choices so far may be made before reduction. More explicitly, spread the graded sheaves and restriction sequences over a finitely generated coefficient domain. Generic freeness applied to the finitely many chart modules and cokernels preserves the exact sequences on fibres. Use relative Serre vanishing over this base for the choice of $a$. The terms of the finite affine \v Cech complexes are flat over the coefficient domain after localization by generic freeness, simultaneously in every degree since the terms come from finite modules over the chart symbol algebras. Inverting local equations to trivialize the twists, or using charts on which $E$ is principal, gives the same flatness for all twists. A bounded complex of flat modules exact in positive degrees remains exact there after base change, and formation of its degree-zero kernel commutes with base change when the complex starts in degree zero. This follows by descending induction on the kernels from the last term. Consequently the indicated graded sections specialize to $U,V$ on the fibres. The finite graded presentations and full-rank free submodules used below spread as well. Their graded Hilbert functions are constant after localization, by spreading finite graded free resolutions and applying generic freeness to the finitely many syzygies.

Write $b_m(l)=[z^l](1+\cdots+z^{p-1})^m$, zero outside the range of this polynomial. Define
\[
 A_j=\dim\mathbb H^0(W,\mathcal K_j(-aE)|_W),\qquad
 B_j=\dim\mathbb H^{-1}(P,\mathcal K_j(-aE)|_P).
\]
By the vanishing above, these are computed by the complexes of sections. We claim that for $0\le j\le r(p-1)$
\[
 A_j\le L_1 b_{r+1}(j)+u_j,\qquad
 B_j\le e b_r(j-p)+w_j,\qquad
 \sum_j u_j=O(p^r),\quad \sum_j w_j=O(p^{r-1})
\]
with nonnegative errors. For a finite graded module of rank $m'$ over a polynomial ring in $m$ normalizing variables, choose $m'$ homogeneous elements forming a basis over its fraction field. Their free span has torsion cokernel of dimension at most $m-1$. Through degree $O(p)$ its cumulative Hilbert function is $O(p^{m-1})$. This also bounds the total contribution of any term of its Koszul complex, since the shifts by multiples of $p$ only lower the degrees sampled. The powers of the variables are a regular sequence on the free span, and its zeroth homology has dimensions given by $m'$ fixed translates of $b_m$. Each fixed translation changes the sum of absolute differences by $O(p^{m-1})$, because
\[
 b_m(j)-b_m(j-1)=b_{m-1}(j)-b_{m-1}(j-p).
\]
Here $b_0(j)$ is $1$ for $j=0$ and $0$ otherwise. The sum of the absolute values of the right side is at most $2p^{m-1}$, and a fixed shift follows by telescoping. The long exact sequence gives the assertion for $U$ and bounds both the zeroth and first homology for $V$ on the first $r$ powers. In particular the first homology for these $r$ powers injects into that of the torsion cokernel. The mapping cone for the last power bounds the first homology in degree $j$ by the previous first homology in degree $j$ plus the previous zeroth homology in degree $j-p$. This proves the claim.

For fixed $j$ put $h_T^i(t)=\dim\mathbb H^i(T,\mathcal K_j(tE)|_T)$ for the groups used below. On $B$ positive hypercohomology is supported over the origin, since away from it the blowup is an isomorphism and the terms have nonpositive cohomological degrees. Put $s=d-j$. For $s\le-a$ one has $h_B^1(s)=0$. Otherwise successive long exact sequences give
\begin{align*}
 h_B^1(s)&\le\sum_{t=-a+1}^s h_E^1(t),\\
 h_E^1(t)&\le\sum_{v=-a}^{t-1} h_W^0(v),\\
 h_W^0(v)&\le A_j+\sum_{w=-a}^{v-1}h_P^{-1}(w).
\end{align*}
Indeed the first restriction has source twist $(t-1)E$ and target $tE$. The angular cuts have class $-E$, so the other two restriction sequences have source twist $tE$ and target $(t-1)E$. The initial positive groups vanish by termwise vanishing. On $P$ the sheaves have base support on a finite scheme, namely a thickening of the intersection of the projectivized tangent cone with the two angular hyperplanes. A single thickening suffices by coherence over the symbol algebra. Every invertible sheaf on this finite scheme is trivial, so $h_P^{-1}(w)=B_j$ for all $w$. With $q_j=(d-j+a)_+$, summation yields
\[
 h_B^1(d-j)\le\binom{q_j+1}{2} A_j+\binom{q_j+1}{3} B_j.
\]
The summed error is $O(p^2p^r+p^3p^{r-1})=O(p^{r+2})$. Extend the nonnegative main terms to the full supports of the two translated cube polynomials. Dividing by $p^N$, the corresponding sums are Riemann sums on the cubes of dimensions $r+1$ and $r$ for $(\delta-S_{r+1})_+^2/2$ and $(\delta-1-S_r)_+^3/6$, with the respective multiplicities $L_1,e$.

Finally restore the discarded torsion. Its projectivization has dimension at most $N-2$ since the sole top cycle is horizontal. It is supported over a fixed thickening of the exceptional divisor. For high symbol degree $l$ use relative Serre vanishing in the symbol direction to compute cohomology on this projectivization. On a projective support of dimension $m$ all cohomology dimensions of a fixed coherent sheaf twisted by two fixed line bundles with exponents of absolute value at most $O(p)$ are $O(p^m)$. To verify this, express each line bundle as a difference of very ample ones. Start with a sufficiently large multiple of $p$ times their sum and subtract one hyperplane at a time to reach the desired twist. At each step the increase in any cohomology dimension is bounded by a cohomology dimension on a hyperplane avoiding the associated primes. The initial bound follows from Serre vanishing and the Hilbert polynomial for the sum of the chosen very ample classes, and the $O(p)$ steps each cost $O(p^{m-1})$ by induction, starting with finite support. The finitely many choices of sections and restriction sequences in this induction spread after localization, as do the relative Serre bounds by the flat complex argument above. Hence the high-degree terms contribute $O(p^{N-2})$ each. The finitely many low symbol degrees contribute at most $O(p^{N-1})$ each by the dimension of $E$, and each occurs at most once for each fixed Koszul index as $j$ varies. The hypercohomology spectral sequence bounds the sum for the torsion complex by the sum for its terms, which is $O(p^{N-1})$. The long exact sequence for the quotient by torsion now proves the lemma.
\end{proof}

\section{The surface trace and the threefold estimate}

\begin{lemma}\label{num:trace}
Let \(V\) be an isolated complete intersection surface singularity
of multiplicity \(e\) and minimal embedding codimension \(r\ge 2\).
Then
\[
 p_g(V)\ge er(r-2)/8.
\]
\end{lemma}
\begin{proof}
Write \(A=\mathcal O_{V,0}\). Choose two general linear parameters
\(u,v\), so \((u,v)\) is a reduction of the maximal ideal
\(\mathfrak m_A\). The projection to the smooth plane with coordinates
\(u,v\) is finite. Since \(A\) is Cohen--Macaulay it is free over
\(R=\mathbb C\{u,v\}\), of rank
\(\dim_{\mathbb C}B=e\), where \(B=A/(u,v)\).
For each \(d\) lift a basis of \(\mathfrak m_B^d/\mathfrak m_B^{d+1}\)
to \(\mathfrak m_A^d\). These lifts \(b_1,\ldots,b_e\), of respective
degrees \(d_1,\ldots,d_e\), form an \(R\)-basis by Nakayama's lemma.

Let \(W\) be the blowup of the plane at the origin, with exceptional
divisor \(E\). Resolve the graph of \(V\dashrightarrow W\) to obtain
a resolution \(\pi:Y\to V\) with a proper generically finite map
\(h:Y\to W\). Then
\(\mathfrak m_A\mathcal O_Y=(u,v)\mathcal O_Y=\mathcal O_Y(-h^*E)\).
Indeed, after dividing the integral dependence equation of any element
of \(\mathfrak m_A\) by the corresponding power of a local generator
of \((u,v)\mathcal O_Y\), the resulting quotient is integral over
the normal local ring of \(Y\).

By finite duality \(\omega_A=\operatorname{Hom}_R(A,\omega_R)\).
For \(\eta\in\pi_*\omega_Y\), the form \(b_i\eta\) lies in
\(\omega_Y(-d_i h^*E)\). The trace on canonical forms for \(h\)
and the projection formula send it to \(\omega_W(-d_i E)\).
Over the locus where the projection is finite and \'etale, the
trace is evaluation of the functional \(b_i\eta\) at \(1\), hence
equals \(\eta(b_i)\). The equality extends as an identity of rational
forms. Since \(K_W\) differs from the pullback of the canonical
divisor of the plane by \(E\), the pushforward of this sheaf to
the plane is \((u,v)^{\max(d_i-1,0)}\omega_R\). Thus
\(\pi_*\omega_Y\) lies in the direct sum of these submodules in
the basis dual to the \(b_i\). Counting monomials of degree less
than \(d_i-1\) gives
\[
 p_g(V)=\operatorname{length}(\omega_A/\pi_*\omega_Y)
 \ge\sum_{i=1}^e\binom{d_i}{2}.
\]

We show that \(\sum_i d_i\ge er/2\).
Write \(B=\mathbb C\{x_1,\ldots,x_r\}/(g_1,\ldots,g_r)\);
the \(g_i\) form a regular sequence of order at least two.
By successively replacing \(x_j\) by \(y_j\) in each \(g_i\)
and dividing the differences by \(x_j-y_j\), write
\[
 g_i(x)-g_i(y)=\sum_j M_{ij}(x,y)(x_j-y_j),\qquad M_{ij}\in(x,y).
\]
In \(B\otimes_{\mathbb C} B\) the element \(\Delta=\det M\)
is annihilated by each \(x_j-y_j\), by the adjugate identity.
Thus contraction on the first factor defines a \(B\)-linear map
\(B^*\to B\), with \(B^*=\operatorname{Hom}_{\mathbb C}(B,\mathbb C)\)
acted on by precomposition with multiplication.
Reducing the output modulo \(\mathfrak m_B\) amounts to pairing
with \(\det M(x,0)\) in \(B\). This element is nonzero. Indeed, over
\(T=\mathbb C\{x_1,\ldots,x_r\}\) the matrix \(M(x,0)\) gives the
map of Koszul resolutions lifting \(B\to\mathbb C\).
On applying \(\operatorname{Ext}_T^r(-,T)\), the induced map
\(\mathbb C\to B\) sends \(1\) to this determinant. It is injective
since \(\operatorname{Ext}_T^{r-1}(\mathfrak m_B,T)=0\), as follows
by a composition series and the Koszul resolution of \(\mathbb C\).
By Nakayama's lemma contraction is surjective, hence bijective.

The matrix of coefficients of \(\Delta\) in the tensor product
of the chosen bases of \(B\) is therefore invertible.
Since \(\Delta\in(x,y)^r\), its \((i,j)\)-entry vanishes for
\(d_i+d_j<r\). This follows by expanding the powers of
\(\mathfrak m_B\otimes B+B\otimes\mathfrak m_B\) in the adapted basis.
A nonzero permutation term in the determinant gives
\(d_i+d_{\sigma(i)}\ge r\) for all \(i\). Summing proves the
claim. Finally,
\[
 d_i(d_i-1)=(d_i-r/2)^2+(r-1)(d_i-r/2)+r(r-2)/4.
\]
Summing this equality proves the lemma.
\end{proof}

\begin{proposition}\label{num:three}
Suppose \(n=3\) and \(r\ge4\). Let \(q=p_g(X)\), \(P=p_g(X_2)\),
\(S=S_r\) and \(\delta=(r+1)/2\). Write \(t_+=\max(t,0)\).
If
\begin{equation}\label{num:twist}
\begin{aligned}
 q+\tfrac12P\le{}&
 e\sum_{k=0}^3\frac{a_{3-k}}{(3-k)!\,k!}
 \mathbb E[S^{3-k}(S-\delta)^k]\\
 &+\frac e6\mathbb E[(\delta-S)_+^3+(\delta-1-S)_+^3]
 +\frac{L_1}2\mathbb E[(\delta-S_{r+1})_+^2],
\end{aligned}
\end{equation}
then \(\mu_3-8q\ge1+e(r^2-r-5)/32\).
\end{proposition}
\begin{proof}
Set \(Y=S-r/2\), \(m=r/2\), and \(V=\mathbb E Y^2=r/12\).
As \(Y\) is symmetric about zero, the four expectations in the sum
in \eqref{num:twist}, in order, are
\[
 m^3+3mV,\qquad 2mV-(m^2+V)/2,\qquad
 mV-V+m/4,\qquad -3V/2-1/8.
\]
The quadratic positive part has expectation \((r+1)/24\)
by symmetry about the mean of \(S_{r+1}\).
Replacing \(Y\) by \(-Y\) in the first cubic positive part
shows that the two cubic terms together have expectation
\(U=\mathbb E|Y+1/2|^3\).
Subtract eight times the right side of \eqref{num:twist} from
\(\mu_3=1+e(D_3a_3-D_2a_2+ra_1-1)\). Using \(L_1=era_1\)
and collecting coefficients gives
\[
 \mu_3-8q\ge1+4P+e\left[
 \frac{r(r+1)}3(a_3-a_2)-\frac{r(r-2)}3a_1+
 \frac{r-5}6-\frac43 U\right].
\]
By \eqref{num:inputs},
\(a_3-a_2\ge a_2(\sqrt{a_2}-1)\ge a_1-1\).
The coefficient of \(a_1-1\) after substitution is \(r>0\).
The surface \(X_2\) has multiplicity \(e\) and minimal codimension
\(r\) since the flag is general and the defining equations have no
linear terms. Lemma~\ref{num:trace} now gives
\[
 \mu_3-8q\ge 1+e\left[(r^2-r-5)/6-4U/3\right].
\]
Independence yields
\(\mathbb E Y^4=r/80+r(r-1)/48\); adding \(3V/2+1/16\)
gives \(\mathbb E(Y+1/2)^4=(5r^2+28r+15)/240\).
By Cauchy--Schwarz,
\[
 U^2\le\mathbb E(Y+1/2)^2\,\mathbb E(Y+1/2)^4
 =\frac{(r+3)(5r^2+28r+15)}{2880}.
\]
After division by \((r^2-r-5)^2\), the right side becomes
\[
 \frac{(1+3/r)(5+28/r+15/r^2)}{2880r(1-1/r-5/r^2)^2}.
\]
Its numerator decreases and its denominator increases for \(r\ge4\).
At \(r=4\) the value is \(161/(320\cdot49)<(13/128)^2\).
Consequently \(U<13(r^2-r-5)/128\), giving the stated bound.
\end{proof}

\section{Proof of Theorem A}
\begin{proof}
By Proposition~\ref{num:weak} it remains to consider $n=3$ and $r\ge4$.
Take a resolution of the strict transform which principalizes the ideal of maximal minors and on which the exceptional divisor has simple normal crossings. Its composite with the blowup is a resolution of $X$ as in Proposition~\ref{sv:bound}. Use the full Jacobian module in both Propositions~\ref{sv:bound} and~\ref{prop:loglift}. Put $\delta=(r+1)/2$.

By \eqref{cart:convex} and \eqref{cart:section} at $k=0$,
\[
 H_X(t)\ge p_g(X)+\lfloor t\rfloor p_g(X_2)
 \qquad(t\in\mathbb R).
\]
Conditional on the first $N-1$ summands, the fractional part of
$S_N-\delta$ is uniform on $[0,1)$. Hence
\[
 \mathbb E\lfloor S_N-\delta\rfloor
 =\frac{r+3}{2}-\frac{r+1}{2}-\frac12=\frac12 .
\]
In Proposition~\ref{sv:bound} impose the finitely many open conditions of
Proposition~\ref{prop:loglift} on the same model. For $d=\lfloor p\delta\rfloor$
the two sums of colengths involve the images of the same spaces
$V_{j,d-j}$ in the same truncated powers. The lower limit in
\eqref{eq:loglift} is at most the upper limit in Proposition~\ref{sv:bound}.
Using its bound and changing the summation index from $i$ to $3-i$
gives \eqref{num:twist}. Proposition~\ref{num:three} gives
the asserted estimate. Since $r^2-r-5\ge7$ for $r\ge4$, this proves the theorem.
\end{proof}

\end{document}